\documentclass{amsart}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{tikz-cd}
\usepackage[hidelinks]{hyperref}

\usepackage[T1,OT1]{fontenc}
\usepackage{listings}
\definecolor{leankeyword}{rgb}{.7,.1,.1}
\definecolor{leansymbol}{rgb}{0,.1,.6}
\definecolor{leansort}{rgb}{.1,.5,.1}
\definecolor{leanbackground}{rgb}{.95,.95,.92}
\newcommand{\leanfont}{\fontencoding{T1}\ttfamily\fontsize{9}{11}\selectfont}
\lstnewenvironment{leanblock}[1][]
  {\endgraf\nointerlineskip\vbox\bgroup\normallineskiplimit=0pt\lstset{#1}}
  {\egroup\nointerlineskip}
\newcommand{\AppRepo}{https://github.com/SunulOh/hyperbolic-dehn}
\newcommand{\AppRevision}{2ffd2ca6dc7d2e88274df05eb77bfdbb89fe97d1}
\newcommand{\AppSource}[2]{\AppRepo/blob/\AppRevision/HyperbolicDehn/#1.lean\#L#2}
\newcommand{\AppDecl}[3]{\href{\AppSource{#1}{#2}}{{\color{blue}\leanfont\detokenize{#3}}}}
\newcommand{\AppResult}[3]{\href{\AppSource{#1}{#2}}{\textcolor{blue}{#3}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\begin{document}

\title[Multiplicity of hyperbolic volumes]{Local boundedness of multiplicities in the volume spectrum of hyperbolic three-manifolds}

\author{Sunul Oh}
\address{Department of Mathematics, POSTECH\\
  77 Cheongam-Ro, Pohang 37673, Republic of Korea}
\email{soonool@postech.ac.kr}


\begin{abstract}
For every $C>0$, the number of isometry classes of connected complete hyperbolic three-manifolds of any given volume $v\le C$ is bounded by a constant depending only on $C$. This answers a question posed by Gromov in 1979. The result follows from a uniform bound on the number of tuples of sufficiently long slopes on a fixed orientable finite-volume cusped hyperbolic three-manifold that yield fillings of volume $v$. The filling theorem has also been formalized in Lean.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents

\section{Introduction}

Let $N(v)$ count the isometry classes of connected complete hyperbolic three-manifolds of volume $v$. The \emph{volume spectrum} consists of the $v>0$ for which $N(v)>0$. Jørgensen and Thurston showed that $N(v)$ is finite for every $v>0$ and that the volume spectrum is well-ordered in $\mathbb{R}$ with order type $\omega^\omega$ \cite[\S6.6]{Thurston}. Although $N(v)$ is unbounded, Gromov asked in 1979 whether it is locally bounded \cite[\S1, p.~42]{Gromov}. We give an affirmative answer to this question.

\begin{theorem}\label{global}
For every $C>0$, there is an integer $B(C)$ such that
\[
N(v)\le B(C) \qquad \text{for all } 0<v\le C.
\]
\end{theorem}

The main part of the proof concerns orientable manifolds and relies on a uniform multiplicity bound for hyperbolic Dehn fillings.

Let $M$ be a connected orientable complete hyperbolic three-manifold of finite volume with $n$ cusps. A \emph{slope} on a cusp torus is a primitive integral homology class up to sign. For a tuple of slopes $\sigma=(\sigma_1,\ldots,\sigma_n)$, we also allow $\sigma_j=\infty$. The \emph{Dehn filling} $M(\sigma)$ is obtained by attaching a solid torus with meridian $\sigma_j$ at each cusp with $\sigma_j\ne\infty$ and leaving the other cusps complete. We equip each slope space extended by $\infty$ with the one-point compactification topology and the space of slope tuples with the product topology.

\begin{theorem}\label{main}
There exist a neighborhood $\mathcal U$ of $(\infty,\ldots,\infty)$ and an integer $B_M$ such that every $\sigma\in\mathcal U$ gives a hyperbolic filling and
\[
\#\{\sigma\in\mathcal U:\operatorname{Vol} M(\sigma)=v\}\le B_M
\qquad \text{for all } v\in\mathbb{R}.
\]
\end{theorem}

The distinction between counting slope tuples and counting isometry classes is relevant to Jeon's question \cite[\S1, Question~1 and \S5, Conjecture~4]{Jeon}. Indeed, for any closed orientable hyperbolic three-manifold $Y$ and any integer $n\ge 2$, there exists an $n$-cusped hyperbolic three-manifold with infinitely many distinct slope tuples yielding $Y$ (Proposition~\ref{cosmetic}). On the other hand, the number of isometry classes of hyperbolic Dehn fillings of a fixed manifold with any prescribed volume is uniformly bounded by Theorem~\ref{global}.

Theorem~\ref{global} follows from Theorem~\ref{main} by Jørgensen--Thurston theory and a reduction to orientable double covers (Section~\ref{isometry}).

Hodgson and Masai constructed infinitely many closed hyperbolic three-manifolds by Dehn filling the figure-eight knot complement, each uniquely determined by its volume among orientable hyperbolic three-manifolds \cite{HM}. They also formulated the question of local boundedness in terms of Dehn fillings \cite[\S9, question~(2)]{HM}. For a one-cusped manifold $M$, let $N_M(v)$ count the slopes yielding hyperbolic Dehn fillings of volume $v$. Jeon proved that $\sup_v N_M(v)<\infty$ when the cusp shape is quadratic \cite[Theorem~1.4]{Jeon}. For a nonquadratic cusp shape, Jeon and the author proved that for each $\varepsilon>0$,
\[
N_M(\operatorname{Vol} M(p,q))=O_{M,\varepsilon}((|p|+|q|)^\varepsilon)
\]
\cite[Theorem~1.13]{JO}. Theorem~\ref{main} gives a uniform bound for all cusp shapes and any number of cusps. For one-cusped manifolds, the finitely many hyperbolic fillings outside $\mathcal U$ can be included in the bound.

\smallskip
\noindent\textbf{Proof outline.}
Using Ax's theorem, Jeon and the author proved that the generalized volume of Dehn fillings of a one-cusped hyperbolic manifold is transcendental as a function of the two filling coefficients \cite[Proposition~5.6]{JO}. In Section~\ref{trans}, we extend this result to manifolds with arbitrarily many cusps and establish a stronger form of transcendence: along every nonconstant algebraic curve in the region of sufficiently long filling coefficients, both the generalized volume and its derivative with respect to an algebraic parameter are transcendental. The proof combines Ax's theorem with the Neumann--Zagier volume differential formula.

In particular, no level set of the generalized volume in this region contains a nonconstant algebraic arc. In Section~\ref{bandcount}, we fix the filling data at some cusps and obtain a uniform bound on the number of integral coefficient tuples on a volume level under the restriction
\[
t^{-1}\le \sqrt{p_j^2+q_j^2}\le t^{-A}
\]
at each varying cusp, where $A\ge 2$ is a fixed integer and $t>0$ is sufficiently small. The bound is uniform also in the fixed filling data. We employ the determinant method in the filling coordinates, but estimate the determinants in the meridian coordinates, which are $O(t)$ at the varying cusps. The difficulty is that the filling coefficients, regarded as functions of the meridian logarithms, become singular as the corresponding logarithms tend to zero. The above restriction allows us to control their growth.

Suppose that polynomial equations have been imposed leaving $r$ free filling coordinates. The absence of algebraic arcs implies that the volume fiber on each regular branch has local complex dimension at most $r-1$. By a decomposition theorem of Binyamini and Novikov, holomorphic functions restricted to such fibers can be approximated to order $\ell$ using a common set of $O(\ell^{r-1})$ monomials. On the other hand, the evaluation matrix for monomials of degree at most $d$ in the free filling coordinates has $\binom{r+d}{r}$ columns. Taking $\ell$ proportional to $d$ and choosing $d$ sufficiently large, the difference between these two quantities yields a determinant estimate strong enough to compensate for the singular behavior of the filling coefficients. For sufficiently small $t$, the determinants have absolute value less than one and hence vanish by integrality. This gives a new polynomial equation of uniformly bounded degree in the free coordinates. Repeating this argument reduces the number of free coordinates to zero and yields the desired uniform bound.

To remove the restriction on the relative lengths of slopes, we first extend the preceding bound to a uniform count in a sufficiently short volume interval using the {\L}ojasiewicz inequality for subanalytic functions (Section~\ref{thin}). By undoing the fillings along sufficiently longer slopes, we obtain partial fillings whose volumes differ from the original volumes by an amount small enough to apply the short-interval estimate. By induction on the number of cusps to be filled, we obtain a uniform bound for sufficiently long fillings with normalized slope lengths at most $T$ and volumes in an interval of length $T^{-k}$ for some fixed integer $k\ge1$ (Theorem~\ref{lengthcount}). Theorem~\ref{main} follows immediately.

\smallskip
\noindent\textbf{Acknowledgements.}
This work was supported by the National Research Foundation of Korea (NRF) grant RS-2025-23323903.

\smallskip
\noindent\textbf{AI Declaration.}
The author used OpenAI's Codex (GPT-6.2 Astra) and ChatGPT for assistance with the technical details of extending the argument to the multi-cusped case, the Lean formalization, and the refinement of the manuscript. The key mathematical ideas are the author's own. The author takes full responsibility for the content of this paper.

\section{Preliminaries}\label{prel}
\subsection{Neumann--Zagier theory}\label{NZthy}

Throughout Sections~\ref{prel}--\ref{scales}, fix a connected orientable complete finite-volume hyperbolic three-manifold $M$ with cusps $1,\ldots,n$. On each cusp torus $T_j$, fix a basis $(\mu_j,\lambda_j)$ of $H_1(T_j;\mathbb{Z})$ with cusp shape $\tau_j$ in the upper half-plane.

Let $m_j,l_j\in\mathbb{C}^\times$ denote the \emph{cusp holonomies}, defined as the squares of suitably chosen eigenvalues of the holonomies of $\mu_j$ and $\lambda_j$, respectively. Define $u_j=\log m_j$ and $v_j=\log l_j$, choosing the branches of the logarithms that vanish at the complete structure. By Neumann and Zagier \cite[\S4, pp.~320--321]{NZ}, the $u_j$ are local holomorphic coordinates on the geometric deformation space. Let $O\subset\mathbb{C}^n$ be a small neighborhood of $0$ in these coordinates and let $v:O\to\mathbb{C}^n$ be the holomorphic map given by $v(u)=(v_1(u),\ldots,v_n(u))$.

In Section~\ref{trans} we will apply field derivations to the cusp holonomies. For this purpose, we express them as rational functions of the shape parameters of an ideal triangulation. By Ge's theorem \cite[Theorem~1.1]{Ge}, $M$ admits a positive geometric ideal triangulation. Fix such a triangulation with $d$ tetrahedra and edge set $\mathcal E$. For $s=(s_1,\ldots,s_d)\in\mathcal S=(\mathbb{C}\setminus\{0,1\})^d$, the three shape parameters associated with the pairs of opposite edges of tetrahedron $a$ are
\[
s_a,\qquad \frac{1}{1-s_a},\qquad \frac{s_a-1}{s_a}.
\]
Multiplying the shape parameters around each edge defines the \emph{edge map} $G:\mathcal S\to(\mathbb{C}^\times)^{\mathcal E}$. Similarly, oriented peripheral curves representing $\mu_j$ and $\lambda_j$ define maps $M_\mu,M_\lambda:\mathcal S\to(\mathbb{C}^\times)^n$ by products of shape parameters with integral exponents. All three maps are rational over $\mathbb{Q}$.

Let $\zeta:O\to\mathcal S$ be the holomorphic map assigning the shape parameters to the logarithmic holonomies $u=(u_1,\ldots,u_n)$. We choose $O$ small enough that the shapes $\zeta(u)$ remain positive throughout $O$. Following Thurston \cite[\S\S4.2--4.3]{Thurston}, we have the edge gluing equations and the cusp holonomy equations
\begin{equation}\label{eqns}
G(\zeta(u))=\mathbf{1},\quad M_\mu(\zeta(u))=e^u,\quad M_\lambda(\zeta(u))=e^{v(u)},
\end{equation}
where $\mathbf{1}$ denotes the tuple with all entries equal to $1$, and exponentials of tuples are taken coordinatewise.

\begin{lemma}\label{jointjacobian}
After shrinking $O$ if necessary, the differential of $(G,M_\mu)$ at $\zeta(u)$ is injective for all $u\in O$.
\end{lemma}

\begin{proof}
Let $s^0=\zeta(0)$. Write the edge gluing equations in terms of $s_k$ and $1-s_k$, and let $R$ be their exponent matrix. By Neumann and Zagier \cite[Theorem~2.2 and Proposition~2.3]{NZ}, $R$ has rank $d-n$, and its row space is isotropic with respect to the standard symplectic form.

Taking logarithmic derivatives sends each vector $(a,b)$ in the complex row space of $R$ to
\[
\left(\frac{a_k}{s_k^0}-\frac{b_k}{1-s_k^0}\right)_{k=1}^d.
\]
This map is injective. Indeed, if $(a,b)$ lies in its kernel, then $b_k=(1/s_k^0-1)a_k$ for every $k$. Applying isotropy to $(a,b)$ and its complex conjugate gives
\[
0=\operatorname{Im}\sum_{k=1}^d\overline{a_k}b_k
=\sum_{k=1}^d|a_k|^2\operatorname{Im}\left(\frac{1}{s_k^0}\right).
\]
Since $\operatorname{Im}s_k^0>0$ for every $k$, we have $a=b=0$. Thus the logarithmic Jacobian has rank $d-n$. Since $G(s^0)=\mathbf{1}$, the logarithmic Jacobian coincides with $G'(s^0)$, and hence $\dim_{\mathbb{C}}\ker G'(s^0)=n$.

Differentiating \eqref{eqns} at $u=0$ gives
\[
G'(s^0)\zeta'(0)=0,\qquad M_\mu'(s^0)\zeta'(0)=\operatorname{id}_{\mathbb{C}^n}.
\]
The first identity gives $\operatorname{im}\zeta'(0)\subseteq\ker G'(s^0)$, while the second implies that $\zeta'(0)$ is injective. Since both spaces have dimension $n$, they coincide. The second identity also implies that $M_\mu'(s^0)$ is injective on $\ker G'(s^0)$. Thus the joint differential of $(G,M_\mu)$ is injective at $s^0$. By continuity, it remains injective at $\zeta(u)$ for all $u\in O$ after shrinking $O$.
\end{proof}

By Neumann and Zagier \cite[Lemma~4.1(a)]{NZ}, there exist holomorphic functions $h_j:O\to\mathbb{C}$ such that
\[
v_j(u)=u_jh_j(u),\qquad h_j(0)=\tau_j.
\]
In particular, $v'(0)=\operatorname{diag}(\tau_1,\ldots,\tau_n)$.

\begin{lemma}\label{positivity}
After shrinking $O$ if necessary, we have $\operatorname{Im} h_j(u)>0$ for all $u\in O$ and $j=1,\ldots,n$, and
\[
\operatorname{Im}\sum_{j=1}^n\overline{\eta_j}(v'(u)\eta)_j>0
\qquad \text{for all } u\in O,\ \eta\in\mathbb{C}^n\setminus\{0\}.
\]
\end{lemma}

\begin{proof}
Since $h_j(0)=\tau_j$ and $\operatorname{Im}\tau_j>0$, we may shrink $O$ so that $\operatorname{Im}h_j(u)>0$ for all $j$. At $u=0$, the left-hand side of the desired inequality is
\[
\sum_{j=1}^n\operatorname{Im}(\tau_j)|\eta_j|^2,
\]
which has a positive minimum on the unit sphere in $\mathbb{C}^n$. By continuity and compactness of the unit sphere, this positivity persists for all unit vectors after shrinking $O$ further. Homogeneity then gives the desired inequality for all nonzero $\eta\in\mathbb{C}^n$.
\end{proof}

For $u_j\ne 0$, the \emph{generalized Dehn filling coefficient} at cusp $j$ is the unique real pair $(p_j,q_j)$ satisfying
\begin{equation}\label{fillingeq}
p_j u_j+q_j v_j(u)=2\pi i.
\end{equation}
Existence and uniqueness follow from $v_j(u)=u_jh_j(u)$ and $\operatorname{Im}h_j(u)>0$. When $u_j=0$, the generalized Dehn filling coefficient is defined to be $\infty$ \cite[\S4, (32)]{NZ}.

We equip $\mathbb{R}^2\cup\{\infty\}$ with the one-point compactification topology and its $n$-fold product with the product topology. Define the \emph{filling coefficient map}
\[
e:O\to(\mathbb{R}^2\cup\{\infty\})^n
\]
by assigning to $u$ its tuple of generalized Dehn filling coefficients. After shrinking $O$ if necessary, $e$ is a homeomorphism onto a neighborhood of $(\infty,\ldots,\infty)$ \cite[\S4, p.~322]{NZ}.

The \emph{support} of a coefficient tuple is the set of cusps with finite coefficients. For each $I\subseteq\{1,\ldots,n\}$, let
\[
\Omega_I(R)=\{(p_j,q_j)_{j\in I}\in(\mathbb{R}^2)^I:p_j^2+q_j^2>R^2\text{ for all }j\in I\}.
\]
Since $e(O)$ is a neighborhood of $(\infty,\ldots,\infty)$, we may choose a common $R>0$ such that, for every $I$, the map $\sigma_I:\Omega_I(R)\to e(O)$ is well defined by
\[
(\sigma_I(x))_j=
\begin{cases}
(p_j,q_j),& j\in I,\\
\infty,& j\notin I,
\end{cases}
\]
where $x=(p_j,q_j)_{j\in I}$. Define $u_I:\Omega_I(R)\to O$ by $u_I=e^{-1}\circ\sigma_I$.

\begin{lemma}\label{fillinganalytic}
After increasing $R$ if necessary, the map $u_I$ is real analytic for every $I\subseteq\{1,\ldots,n\}$.
\end{lemma}

\begin{proof}
Fix $I\subseteq\{1,\ldots,n\}$ and consider the jointly real analytic map $F:\Omega_I(R)\times O\to\mathbb{C}^n$ defined by
\[
F_j(x,u)=
\begin{cases}
u_j+\dfrac{q_j}{p_j+q_j\tau_j}(v_j(u)-\tau_j u_j)
-\dfrac{2\pi i}{p_j+q_j\tau_j},& j\in I,\\[6pt]
u_j,& j\notin I.
\end{cases}
\]
By construction, $F(x,u_I(x))=0$. Since
\[
\left|\frac{q_j}{p_j+q_j\tau_j}\right|
\le \frac{1}{\operatorname{Im}\tau_j}
\]
and $v'(0)=\operatorname{diag}(\tau_1,\ldots,\tau_n)$, the partial derivative $D_uF(x,u)$ converges to $\operatorname{id}_{\mathbb{C}^n}$ as $u\to 0$, uniformly in $x$ and $I$. By continuity of $e^{-1}$ at $(\infty,\ldots,\infty)$, increasing $R$ ensures that $D_uF(x,u_I(x))$ is invertible for every $I$ and $x\in\Omega_I(R)$. The real analytic implicit function theorem gives a local real analytic solution at each such point, which coincides with $u_I$ by continuity and local uniqueness.
\end{proof}

Let $W:O\to\mathbb{R}$ be the sum of the volumes of the ideal tetrahedra with shape parameters $\zeta(u)$. The function $W$ is real analytic and, by the Neumann--Zagier volume differential formula \cite[\S5, (45)]{NZ}, satisfies
\begin{equation}\label{voldiff}
2\,dW=\sum_{j=1}^n
(\operatorname{Re}v_j\,d\operatorname{Im}u_j
-\operatorname{Re}u_j\,d\operatorname{Im}v_j).
\end{equation}
The \emph{generalized filling volume} is the function $W\circ e^{-1}:e(O)\to\mathbb{R}$. For each support $I$, define the real analytic function
\[
V_I:\Omega_I(R)\to\mathbb{R},\qquad V_I(x)=W(u_I(x)).
\]

\begin{lemma}\label{fillingvolume}
Let $x\in\Omega_I(R)$ consist of primitive integral pairs and let $\sigma$ be the corresponding slope tuple, with $\sigma_j=\infty$ for $j\notin I$. Then $M(\sigma)$ is hyperbolic and
\[
V_I(x)=\operatorname{Vol}M(\sigma).
\]
\end{lemma}

\begin{proof}
By Thurston's hyperbolic Dehn filling theorem \cite[Lemma~5.8.1 and Theorem~5.8.2]{Thurston}, the metric corresponding to $u_I(x)$ completes to the hyperbolic manifold $M(\sigma)$ by adding a core geodesic at each filled cusp \cite[\S4, p.~322]{NZ}. Since these geodesics have zero volume, the equality follows.
\end{proof}

Replacing the chosen peripheral eigenvalues at cusp $j$ by their inverses changes $(u_j,v_j)$ to $(-u_j,-v_j)$ and hence $(p_j,q_j)$ to $(-p_j,-q_j)$, without changing the slope \cite[\S4, pp.~322--323]{NZ}. For each slope at each cusp of $M$, we fix a primitive integral representative once and for all.

\subsection{Differential algebra}\label{diffalg}

For the basic facts on derivations and Kähler differentials, we refer to \cite[\S\S1.8--1.9]{ADH}.

Let $k\subset F$ be fields and $V$ an $F$-vector space. A \emph{$k$-derivation} is a $k$-linear map $\delta:F\to V$ satisfying the Leibniz rule
\[
\delta(fg)=f\delta(g)+g\delta(f).
\]
The set of $k$-derivations from $F$ to $V$ forms an $F$-vector space, denoted by $\operatorname{Der}_k(F,V)$. For a derivation $D:F\to F$, the \emph{constant field} of $D$ is $\ker D$.

\begin{theorem}[Ax {\cite[(SD)]{Ax}}]\label{axsd}
Let $F$ be a field of characteristic zero with a derivation $D$ and constant field $C$. Let $m\ge 1$ and suppose that $y_1,\ldots,y_m,z_1,\ldots,z_m\in F^\times$ satisfy
\[
Dy_j=\frac{Dz_j}{z_j}\qquad \text{for all } j=1,\ldots,m.
\]
If $Dy_1,\ldots,Dy_m$ are linearly independent over $\mathbb{Q}$, then
\[
\operatorname{trdeg}_C C(y_1,\ldots,y_m,z_1,\ldots,z_m)\ge m+1.
\]
\end{theorem}

We will apply Ax's theorem to a field of meromorphic germs with the ordinary derivative $D$. We will also consider arbitrary derivations of the same field. Unlike ordinary differentiation, an arbitrary field derivation need not satisfy the chain rule for holomorphic functions. The chain rule for rational functions over its constant field, however, follows from the Leibniz rule. This is why we use the rational maps introduced in Section~\ref{NZthy} when applying field derivations to the cusp holonomies.

The space of \emph{Kähler differentials} $\Omega_{F/k}$ is the $F$-vector space generated by the symbols $df$ for $f\in F$, subject to the relations
\[
d(f+g)=df+dg,\qquad d(fg)=f\,dg+g\,df,\qquad dc=0
\]
for all $f,g\in F$ and $c\in k$. The map $d:F\to\Omega_{F/k}$ is the \emph{universal $k$-derivation}: every $\delta\in\operatorname{Der}_k(F,V)$ factors uniquely through an $F$-linear map $\widetilde{\delta}:\Omega_{F/k}\to V$ such that $\widetilde{\delta}\circ d=\delta$. Conversely, every $F$-linear map $L:\Omega_{F/k}\to V$ gives a $k$-derivation $L\circ d$, since
\[
L(d(fg))=fL(dg)+gL(df).
\]
Thus we have a natural $F$-linear isomorphism
\[
\operatorname{Hom}_F(\Omega_{F/k},V)
\cong \operatorname{Der}_k(F,V),
\qquad L\mapsto L\circ d.
\]
In particular, $\operatorname{Der}_k(F,F)$ is naturally identified with the dual of $\Omega_{F/k}$. For $\omega\in\Omega_{F/k}$ and $\delta\in\operatorname{Der}_k(F,F)$, we write
\[
\omega(\delta):=\widetilde{\delta}(\omega),
\qquad (df)(\delta)=\delta(f).
\]

In characteristic zero, elements of $F$ are algebraically independent over $k$ if and only if their Kähler differentials are linearly independent over $F$ \cite[Lemma~1.9.9]{ADH}.

\begin{lemma}\label{der-rank}
Let $k\subset F$ be fields of characteristic zero and let $b=(b_1,\ldots,b_e)\in F^e$. Then
\[
\dim_F\{(\delta(b_1),\ldots,\delta(b_e)):\delta\in\operatorname{Der}_k(F,F)\}
\ge \operatorname{trdeg}_k k(b).
\]
\end{lemma}

\begin{proof}
After reordering, let $b_1,\ldots,b_r$ be a maximal algebraically independent subtuple of $b$ over $k$. By the preceding criterion, $db_1,\ldots,db_r$ are linearly independent over $F$. Extend them to a basis $\mathcal B$ of $\Omega_{F/k}$.

For each $i=1,\ldots,r$, define an $F$-linear functional $L_i:\Omega_{F/k}\to F$ by
\[
L_i(db_i)=1,\qquad L_i(\beta)=0
\qquad \text{for all } \beta\in\mathcal B\setminus\{db_i\}.
\]
The composition $\delta_i:=L_i\circ d$ is therefore a $k$-derivation. By construction,
\[
\delta_i(b_j)=L_i(db_j)=
\begin{cases}
1 & \text{if } i=j,\\
0 & \text{if } i\ne j
\end{cases}
\qquad \text{for all } j=1,\ldots,r.
\]
The projections of the vectors $(\delta_i(b_1),\ldots,\delta_i(b_e))$, for $i=1,\ldots,r$, onto the first $r$ coordinates form the standard basis of $F^r$. Hence these vectors are linearly independent over $F$. Since $r=\operatorname{trdeg}_k k(b)$, the desired inequality follows.
\end{proof}

Let $\Omega^\bullet_{F/k}=\bigwedge^\bullet_F\Omega_{F/k}$ be the exterior algebra of $\Omega_{F/k}$, with $\Omega^r_{F/k}=\bigwedge^r_F\Omega_{F/k}$ for $r\ge 0$ and $\Omega^0_{F/k}=F$. The universal derivation extends to the \emph{de Rham differential}, a $k$-linear map $d:\Omega^r_{F/k}\to\Omega^{r+1}_{F/k}$ characterized by
\[
d(f_0\,df_1\wedge\cdots\wedge df_r)
=df_0\wedge df_1\wedge\cdots\wedge df_r
\]
for $f_0,\ldots,f_r\in F$ \cite[\href{https://stacks.math.columbia.edu/tag/0FKF}{Tag 0FKF}]{Stacks}. It follows that $d^2=0$ and that $d$ satisfies the graded Leibniz rule
\[
d(\alpha\wedge\beta)=d\alpha\wedge\beta+(-1)^r\alpha\wedge d\beta
\]
for $\alpha\in\Omega^r_{F/k}$ and $\beta\in\Omega^\bullet_{F/k}$.

A $2$-form in $\Omega^2_{F/k}$ can be evaluated on two derivations as an alternating bilinear form. In particular, for $\alpha,\beta\in\Omega_{F/k}$ and $\delta,\epsilon\in\operatorname{Der}_k(F,F)$,
\[
(\alpha\wedge\beta)(\delta,\epsilon)
=\alpha(\delta)\beta(\epsilon)-\alpha(\epsilon)\beta(\delta).
\]
Consequently, for $f,g\in F$,
\[
(df\wedge dg)(\delta,\epsilon)
=\delta(f)\epsilon(g)-\epsilon(f)\delta(g).
\]

\section{Transcendence of volume along algebraic curves}\label{trans}

For a real or complex analytic function $f$ defined near $t_0\in\mathbb{R}$, let $[f]$ denote its germ at $t_0$. The fields of real- and complex-valued meromorphic germs at $t_0$ are respectively
\[
K=\operatorname{Frac}\mathbb{R}\{t-t_0\},\qquad E=K(i),
\]
where $\mathbb{R}\{t-t_0\}$ denotes the ring of convergent real power series in $t-t_0$. By abuse of notation, we also write $t$ for the germ of the identity function. Thus $\mathbb{R}(t)$ is a subfield of $K$.

\begin{theorem}\label{transmain}
There is $R_M>0$ with the following property. For a nonempty subset $I\subseteq\{1,\ldots,n\}$ and an open interval $(a,b)$ containing $t_0$, consider a nonconstant real analytic curve
\[
\gamma:(a,b)\longrightarrow\Omega_I(R_M),\qquad
t\longmapsto(p_j(t),q_j(t))_{j\in I}.
\]
Suppose that $[p_j]$ and $[q_j]$ are algebraic over $\mathbb{R}(t)$ for every $j\in I$. Then the germs
\[
[V_I\circ\gamma],\qquad [(V_I\circ\gamma)']
\]
are each transcendental over $\mathbb{R}(t)$.
\end{theorem}

By a \emph{real algebraic arc}, we mean an arc contained in a real algebraic curve.

\begin{corollary}\label{noarc}
With the same $R_M$, for every nonempty $I\subseteq\{1,\ldots,n\}$ and every $v\in\mathbb{R}$, the level $\{x\in\Omega_I(R_M):V_I(x)=v\}$ contains no nonconstant real algebraic arc.
\end{corollary}

\begin{proof}
Suppose that the level contains a nonconstant real algebraic arc. Near a nonsingular point of the underlying algebraic curve, the arc admits a real analytic parametrization $\gamma$ by a filling coefficient $t$. Since the function field of the corresponding irreducible component has transcendence degree one over $\mathbb{R}$ \cite[\href{https://stacks.math.columbia.edu/tag/00P0}{Tag 00P0}]{Stacks}, all coordinate functions of $\gamma$ are algebraic over $\mathbb{R}(t)$. The identity $V_I\circ\gamma=v$ contradicts Theorem~\ref{transmain}.
\end{proof}

When only one cusp is filled, the leading term of the volume difference,
\[
\frac{\pi^2\operatorname{Im}\tau}{|p+\tau q|^2},
\]
has elliptical level curves \cite[Theorem~1A and Proposition~4.3]{NZ}. In contrast, Corollary~\ref{noarc} shows that no segment of an actual volume contour lies on an algebraic curve. The exclusion of algebraic arcs will be used in Section~\ref{bandcount} to obtain a dimension drop.

\subsection{Variations of cusp holonomies and their logarithms}

Choose $R_M$ sufficiently large so that, for every nonempty $I\subseteq\{1,\ldots,n\}$, the map $u_I:\Omega_I(R_M)\to O$ is real analytic by Lemma~\ref{fillinganalytic}, where the conclusions of Lemmas~\ref{jointjacobian} and \ref{positivity} hold throughout $O$. Fix $\gamma$ and $t_0$ as in Theorem~\ref{transmain}, and put $u(t)=u_I(\gamma(t))$ and $F=[V_I\circ\gamma]$.

Ordinary differentiation with respect to $t$ defines a derivation $D$ on both $K$ and $E$. Since a Laurent series with zero derivative is constant, the constant fields of $D$ on $K$ and $E$ are $\mathbb{R}$ and $\mathbb{C}$, respectively. Every $\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)$ extends to a $\mathbb{C}$-derivation $\delta_{\mathbb{C}}$ of $E$ by
\[
\delta_{\mathbb{C}}(a+ib)=\delta(a)+i\delta(b)
\qquad \text{for all } a,b\in K.
\]
This extension commutes with complex conjugation.

By abuse of notation, we write $p_j,q_j,u_j,v_j,m_j,l_j$ for the germs of the corresponding functions along $\gamma$. Put $N=2|I|$ and consider the tuples
\[
Z=((u_j)_{j\in I},(v_j)_{j\in I})\in E^N,\qquad
Y=((m_j)_{j\in I},(l_j)_{j\in I})\in(E^\times)^N,
\]
where the indices in $I$ are taken in increasing order.

To apply Ax's theorem, we introduce two $K$-linear subspaces of $K^N\times K^N$:
\[
\begin{aligned}
\mathcal V_Z&=\{(\operatorname{Re}(\delta_{\mathbb{C}}Z),\operatorname{Im}(\delta_{\mathbb{C}}Z)):
\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)\},\\
\mathcal V_Y&=\{(\operatorname{Re}(\delta_{\mathbb{C}}Y/Y),\operatorname{Im}(\delta_{\mathbb{C}}Y/Y)):
\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)\}.
\end{aligned}
\]
All operations on tuples are performed coordinatewise. The normalization by $Y$ expresses the variations of the cusp holonomies in logarithmic tangent coordinates.

Let $m_0$ be the dimension of the $\mathbb{Q}$-linear span of the entries of $(DZ,D\overline Z)$ in $E$.

\begin{lemma}\label{ranklemma}
We have $m_0>0$ and
\[
\dim_K\mathcal V_Z+\dim_K\mathcal V_Y\ge m_0+1.
\]
\end{lemma}

\begin{proof}
First, the logarithms recover the finite filling coefficients. For each $j\in I$, we have $u_j\ne0$ by \eqref{fillingeq} and $v_j=u_jh_j(u)$. Taking real and imaginary parts of the filling equation gives
\[
\begin{pmatrix}
\operatorname{Re}u_j&\operatorname{Re}v_j\\
\operatorname{Im}u_j&\operatorname{Im}v_j
\end{pmatrix}
\binom{p_j}{q_j}=\binom{0}{2\pi}.
\]
The determinant is
\[
J_j=\operatorname{Im}(\overline{u_j}v_j)
=|u_j|^2\operatorname{Im}h_j(u)>0
\]
by Lemma~\ref{positivity}. Hence Cramer's rule gives
\begin{equation}\label{cramer}
J_jp_j=-2\pi\operatorname{Re}v_j,\qquad
J_jq_j=2\pi\operatorname{Re}u_j.
\end{equation}
If $m_0=0$, then $DZ=0$, so all logarithms are constant. By \eqref{cramer}, this would make $\gamma$ constant, a contradiction. Thus $m_0>0$.

We claim that
\begin{equation}\label{ranks}
\begin{aligned}
\dim_K\mathcal V_Z&\ge\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Z,\overline Z),\\
\dim_K\mathcal V_Y&\ge\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Y,\overline Y).
\end{aligned}
\end{equation}
Taking real and imaginary parts and adjoining $i$ gives
\[
\begin{aligned}
\mathbb{C}(Z,\overline Z)&=\mathbb{R}(\operatorname{Re}Z,\operatorname{Im}Z)(i),\\
\mathbb{C}(Y,\overline Y)&=\mathbb{R}(\operatorname{Re}Y,\operatorname{Im}Y)(i).
\end{aligned}
\]
Since adjoining $i$ gives an algebraic extension, we have
\[
\begin{aligned}
\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Z,\overline Z)
&=\operatorname{trdeg}_{\mathbb{R}}\mathbb{R}(\operatorname{Re}Z,\operatorname{Im}Z),\\
\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Y,\overline Y)
&=\operatorname{trdeg}_{\mathbb{R}}\mathbb{R}(\operatorname{Re}Y,\operatorname{Im}Y).
\end{aligned}
\]
Apply Lemma~\ref{der-rank} to the real and imaginary coordinates of each tuple in $K$. For $Z$, their derivation values give $\mathcal V_Z$. For $Y$, coordinatewise multiplication by $1/Y_\nu$ is an invertible $K$-linear map on $E^N$, so normalization preserves dimension. This proves \eqref{ranks}.

Ordinary differentiation gives
\[
\frac{DY_\nu}{Y_\nu}=DZ_\nu,\qquad
\frac{D\overline Y_\nu}{\overline Y_\nu}=D\overline Z_\nu
\qquad \text{for all } \nu=1,\ldots,N.
\]
Select $m_0$ entries of $(DZ,D\overline Z)$ that are linearly independent over $\mathbb{Q}$. The corresponding entries of $(Z,\overline Z)$ are nonzero, as are their associated holonomies. Applying Theorem~\ref{axsd} to these pairs in $(E,D)$, whose constant field is $\mathbb{C}$, gives
\[
\begin{aligned}
m_0+1
&\le\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Z,\overline Z,Y,\overline Y)\le\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Z,\overline Z)
+\operatorname{trdeg}_{\mathbb{C}}\mathbb{C}(Y,\overline Y).
\end{aligned}
\]
Combining this with \eqref{ranks} gives the desired inequality.
\end{proof}

We next construct a common ambient space for $\mathcal V_Z$ and $\mathcal V_Y$. Define the spaces of $\mathbb{Q}$-linear relations
\[
\begin{aligned}
L_{\mathrm{Re}}&=\{r\in\mathbb{Q}^N:r\cdot D\operatorname{Re}Z=0\},\\
L_{\mathrm{Im}}&=\{r\in\mathbb{Q}^N:r\cdot D\operatorname{Im}Z=0\},
\end{aligned}
\]
and the corresponding $K$-linear subspaces
\[
\begin{aligned}
U_{\mathrm{Re}}&=\{x\in K^N:r\cdot x=0\ \text{for all } r\in L_{\mathrm{Re}}\},\\
U_{\mathrm{Im}}&=\{y\in K^N:r\cdot y=0\ \text{for all } r\in L_{\mathrm{Im}}\}.
\end{aligned}
\]

\begin{lemma}\label{relationslemma}
Both $\mathcal V_Z$ and $\mathcal V_Y$ lie in $U_{\mathrm{Re}}\times U_{\mathrm{Im}}$, and
\[
\dim_K(U_{\mathrm{Re}}\times U_{\mathrm{Im}})=m_0.
\]
\end{lemma}

\begin{proof}
Since a basis of $L_{\mathrm{Re}}$ over $\mathbb{Q}$ remains linearly independent over $K$, we have
\[
\dim_K U_{\mathrm{Re}}
=N-\dim_{\mathbb{Q}}L_{\mathrm{Re}}
=\dim_{\mathbb{Q}}\operatorname{span}_{\mathbb{Q}}\{D\operatorname{Re}Z_\nu:\nu=1,\ldots,N\},
\]
and similarly for $U_{\mathrm{Im}}$. The half sums and half differences of $DZ_\nu$ and $D\overline Z_\nu$ are $D\operatorname{Re}Z_\nu$ and $iD\operatorname{Im}Z_\nu$, respectively. Since $E=K\oplus iK$, the dimensions of their respective $\mathbb{Q}$-linear spans add up to $m_0$.

If $r\in L_{\mathrm{Re}}$, then $r\cdot\operatorname{Re}Z\in\mathbb{R}$ and hence $r\cdot\delta(\operatorname{Re}Z)=0$ for every $\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)$. The same argument for $L_{\mathrm{Im}}$ proves that $\mathcal V_Z\subset U_{\mathrm{Re}}\times U_{\mathrm{Im}}$.

For $\mathcal V_Y$, take $r_+\in L_{\mathrm{Re}}$ and $r_-\in L_{\mathrm{Im}}$. Clearing denominators gives integer vectors $k_+$ and $k_-$. Put
\[
B_+=\prod_{\nu=1}^N(Y_\nu\overline Y_\nu)^{k_{+,\nu}},
\qquad
B_-=\prod_{\nu=1}^N\left(\frac{Y_\nu}{\overline Y_\nu}\right)^{k_{-,\nu}}.
\]
Ordinary differentiation gives
\[
\begin{aligned}
\frac{DB_+}{B_+}&=\sum_{\nu=1}^N k_{+,\nu}\left(
\frac{DY_\nu}{Y_\nu}
+\frac{D\overline Y_\nu}{\overline Y_\nu}
\right)\\
&=\sum_{\nu=1}^N k_{+,\nu}(DZ_\nu+D\overline Z_\nu)=2k_+\cdot D\operatorname{Re}Z=0.
\end{aligned}
\]
Similarly, $\frac{DB_-}{B_-}=2i k_-\cdot D\operatorname{Im}Z=0$. Thus $B_+,B_-\in\mathbb{C}^\times$. Applying $\delta_{\mathbb{C}}$ and using its commutation with complex conjugation gives
\[
0=\frac{\delta_{\mathbb{C}}B_+}{B_+}
=\sum_{\nu=1}^N k_{+,\nu}\left(\frac{\delta_{\mathbb{C}}Y_\nu}{Y_\nu}+\frac{\delta_{\mathbb{C}}\overline Y_\nu}{\overline Y_\nu}\right)
=2k_+\cdot\operatorname{Re}(\delta_{\mathbb{C}}Y/Y).
\]
Similarly, $\frac{\delta_{\mathbb{C}}B_-}{B_-}=2i k_-\cdot\operatorname{Im}(\delta_{\mathbb{C}}Y/Y)=0$. Since $k_+$ and $k_-$ are obtained from $r_+$ and $r_-$ by clearing denominators, the same relations hold for $r_+$ and $r_-$. Hence $\mathcal V_Y\subset U_{\mathrm{Re}}\times U_{\mathrm{Im}}$.
\end{proof}

\subsection{The volume differential}

Consider the one-form
\[
\theta=\sum_{j\in I}(\operatorname{Re}v_j\,d\operatorname{Im}u_j-\operatorname{Re}u_j\,d\operatorname{Im}v_j)
\in\Omega_{K/\mathbb{R}}.
\]
Note that $\theta$ is defined in terms of Kähler differentials, whereas \eqref{voldiff} involves ordinary differential forms. Thus \eqref{voldiff} does not directly imply that $\theta=2dF$.

Following the ordering of $Z$, write the elements of $K^N$ as
\[
x=((x_{\mu,j})_{j\in I},(x_{\lambda,j})_{j\in I}),\qquad
y=((y_{\mu,j})_{j\in I},(y_{\lambda,j})_{j\in I}).
\]
Define the $K$-bilinear form
\[
P:K^N\times K^N\to K,\qquad
P(x,y)=\sum_{j\in I}(x_{\mu,j}y_{\lambda,j}-x_{\lambda,j}y_{\mu,j}).
\]

\begin{lemma}\label{formlemma}
We have $\theta=2DF\,dt$. If $DF$ is algebraic over $\mathbb{R}(t)$, then $d\theta=0$. Moreover, if $d\theta=0$, then
\[
P(x,y')=P(x',y)\qquad \text{for all } (x,y),(x',y')\in\mathcal V_Z.
\]
\end{lemma}

\begin{proof}
By the hypothesis of Theorem~\ref{transmain}, each $p_j,q_j$ is algebraic over $\mathbb{R}(t)$. For any germ $g\in K$ algebraic over $\mathbb{R}(t)$, applying the universal derivation $d$ to its minimal polynomial equation $A(g)=0$, where $A(T)=\sum_k a_k(t)T^k$, gives
\[
A'(g)\,dg=-\sum_k a_k'(t)g^k\,dt.
\]
Since the characteristic is zero, $A'(g)\ne0$, and hence $dg\in K\,dt$. In particular, $dp_j,dq_j\in K\,dt$ for every $j\in I$.

Substituting \eqref{cramer} into the definition of $\theta$ and applying $d$ to the imaginary part of \eqref{fillingeq}, we obtain
\[
\begin{aligned}
2\pi\theta
&=-\sum_{j\in I}J_j(p_j\,d\operatorname{Im}u_j+q_j\,d\operatorname{Im}v_j),\\
0&=\operatorname{Im}u_j\,dp_j+p_j\,d\operatorname{Im}u_j+
\operatorname{Im}v_j\,dq_j+q_j\,d\operatorname{Im}v_j.
\end{aligned}
\]
It follows that
\[
2\pi\theta=\sum_{j\in I}J_j
\bigl(\operatorname{Im}u_j\,dp_j+\operatorname{Im}v_j\,dq_j\bigr).
\]
Thus $\theta=h\,dt$ for some $h\in K$. Evaluating on the ordinary derivation $D$ and using the Neumann--Zagier volume differential formula \eqref{voldiff} along $u(t)$, we obtain
\[
\begin{aligned}
h=hDt=\theta(D)
&=\sum_{j\in I}\bigl(\operatorname{Re}v_j\,D\operatorname{Im}u_j-\operatorname{Re}u_j\,D\operatorname{Im}v_j\bigr)\\
&=2[(W\circ u)']=2DF.
\end{aligned}
\]
Here the complete cusps contribute zero. By the graded Leibniz rule and $d^2=0$, we have
\[
\theta=2DF\,dt,\qquad d\theta=2\,d(DF)\wedge dt.
\]
If $DF$ is algebraic over $\mathbb{R}(t)$, then the argument above gives $d(DF)\in K\,dt$, so $d\theta=0$.

Now suppose that $d\theta=0$. Take any $(x,y),(x',y')\in\mathcal V_Z$ arising from derivations $\delta,\epsilon\in\operatorname{Der}_{\mathbb{R}}(K,K)$, respectively. Thus, for example, $x_{\lambda,j}=\delta(\operatorname{Re}v_j)$ and $y'_{\mu,j}=\epsilon(\operatorname{Im}u_j)$. Applying the de Rham differential to $\theta$ and evaluating the resulting $2$-form on $\delta,\epsilon$ as in Section~\ref{diffalg}, we obtain
\[
\begin{aligned}
d\theta(\delta,\epsilon)=\sum_{j\in I}\bigl(&
\delta(\operatorname{Re}v_j)\epsilon(\operatorname{Im}u_j)-\epsilon(\operatorname{Re}v_j)\delta(\operatorname{Im}u_j)\\
&-\delta(\operatorname{Re}u_j)\epsilon(\operatorname{Im}v_j)+\epsilon(\operatorname{Re}u_j)\delta(\operatorname{Im}v_j)\bigr)\\
&=-P(x,y')+P(x',y).
\end{aligned}
\]
Since $d\theta=0$, the desired identity follows.
\end{proof}

\subsection{Positivity of the holonomy pairing}

Consider the cusp holonomies at all cusps:
\[
m=(e^{u_j})_{j=1}^n,\qquad l=(e^{v_j})_{j=1}^n.
\]
For $j\notin I$, we have $m_j=l_j=1$.

\begin{lemma}\label{holonomytangent}
For every $\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)$, we have
\[
\frac{\delta_{\mathbb{C}}l}{l}=v'(u)\frac{\delta_{\mathbb{C}}m}{m}.
\]
Here $v'(u)$ denotes the germ of the complex Jacobian of the longitude map evaluated along $u(t)$.
\end{lemma}

\begin{proof}
At the shape germ $s=[\zeta\circ u]$, equations \eqref{eqns} give $G(s)=\mathbf{1}$, $M_\mu(s)=m$, and $M_\lambda(s)=l$. For a rational map $g$ over $\mathbb{C}$ whose denominators are nonzero at $s$, the Leibniz and quotient rules give
\[
\delta_{\mathbb{C}}(g(s))=g'(s)\delta_{\mathbb{C}}s.
\]
Applying this rule to the three rational maps gives the left column below. Differentiating \eqref{eqns} holomorphically with respect to the meridian coordinates and evaluating along $u(t)$ gives the right column. All Jacobians are regarded as matrices over $E$.
\[
\begin{aligned}
G'(s)\delta_{\mathbb{C}}s&=0,
&G'(s)\zeta'(u)&=0,\\
M_\mu'(s)\delta_{\mathbb{C}}s&=\delta_{\mathbb{C}}m,
&M_\mu'(s)\zeta'(u)&=\operatorname{diag}(m),\\
M_\lambda'(s)\delta_{\mathbb{C}}s&=\delta_{\mathbb{C}}l,
&M_\lambda'(s)\zeta'(u)&=\operatorname{diag}(l)v'(u).
\end{aligned}
\]
Thus $\delta_{\mathbb{C}}s$ and $\zeta'(u)(\delta_{\mathbb{C}}m/m)$ have the same images under $G'(s)$ and $M_\mu'(s)$. By Lemma~\ref{jointjacobian}, a maximal minor of the joint Jacobian is nonzero at $t_0$ and hence invertible in $E$. Therefore
\[
\delta_{\mathbb{C}}s=\zeta'(u)\frac{\delta_{\mathbb{C}}m}{m}.
\]
Substituting into the longitude equation gives
\[
\delta_{\mathbb{C}}l=M_\lambda'(s)\delta_{\mathbb{C}}s
=M_\lambda'(s)\zeta'(u)\frac{\delta_{\mathbb{C}}m}{m}
=\operatorname{diag}(l)v'(u)\frac{\delta_{\mathbb{C}}m}{m},
\]
which proves the lemma.
\end{proof}

\begin{lemma}\label{holonomypairing}
For every nonzero $(x,y)\in\mathcal V_Y$, we have $P(x,y)\ne0$.
\end{lemma}

\begin{proof}
Choose $\delta\in\operatorname{Der}_{\mathbb{R}}(K,K)$ realizing $(x,y)$. By the definition of $\mathcal V_Y$,
\[
x_{\mu,j}+iy_{\mu,j}=\frac{\delta_{\mathbb{C}}m_j}{m_j},\qquad
x_{\lambda,j}+iy_{\lambda,j}=\frac{\delta_{\mathbb{C}}l_j}{l_j}
\qquad \text{for all } j\in I.
\]
The logarithmic variations vanish at the complete cusps. By Lemma~\ref{holonomytangent}, if $\delta_{\mathbb{C}}m/m=0$, then $\delta_{\mathbb{C}}l/l=0$, contrary to $(x,y)\ne0$. Using the definition of $P$ and Lemma~\ref{holonomytangent}, we obtain
\[
\begin{aligned}
P(x,y)&=\operatorname{Im}\sum_{j=1}^n
\overline{\left(\frac{\delta_{\mathbb{C}}m_j}{m_j}\right)}
\frac{\delta_{\mathbb{C}}l_j}{l_j}\\
&=\operatorname{Im}\sum_{j=1}^n
\overline{\left(\frac{\delta_{\mathbb{C}}m_j}{m_j}\right)}
\left(v'(u)\frac{\delta_{\mathbb{C}}m}{m}\right)_j.
\end{aligned}
\]
On a sufficiently small punctured interval about $t_0$, all the meromorphic representatives are defined and at least one component of $\delta_{\mathbb{C}}m/m$ is nowhere zero. By Lemma~\ref{positivity}, the last expression is strictly positive throughout this interval and hence represents a nonzero germ.
\end{proof}

\subsection{Proof of Theorem~\ref{transmain}}

\begin{proof}
Suppose that $d\theta=0$. Let $\operatorname{pr}_2:K^N\times K^N\to K^N$ be the projection onto the second factor and put
\[
\mathcal V_Z^0=\{x\in K^N:(x,0)\in\mathcal V_Z\}.
\]
Then we have
\[
\dim_K(\mathcal V_Z^0\times\operatorname{pr}_2(\mathcal V_Z))=\dim_K\mathcal V_Z.
\]
For any $x\in\mathcal V_Z^0$ and $y\in\operatorname{pr}_2(\mathcal V_Z)$, choose $x'\in K^N$ such that $(x',y)\in\mathcal V_Z$. Applying Lemma~\ref{formlemma} to $(x,0)$ and $(x',y)$, we obtain $P(x,y)=P(x',0)=0$. By Lemma~\ref{holonomypairing}, it follows that
\[
(\mathcal V_Z^0\times\operatorname{pr}_2(\mathcal V_Z))\cap\mathcal V_Y=\{0\}.
\]
Since both subspaces lie in $U_{\mathrm{Re}}\times U_{\mathrm{Im}}$ by Lemma~\ref{relationslemma}, we obtain
\[
\dim_K\mathcal V_Z+\dim_K\mathcal V_Y\le m_0,
\]
contradicting Lemma~\ref{ranklemma}.

Thus $d\theta\ne0$, and Lemma~\ref{formlemma} implies that $DF$ is transcendental over $\mathbb{R}(t)$.

If $F$ were algebraic over $\mathbb{R}(t)$, with minimal polynomial $A(T)=\sum_k a_k(t)T^k$, ordinary differentiation of $A(F)=0$ would give
\[
DF=-\frac{\sum_k a_k'(t)F^k}{A'(F)}\in\mathbb{R}(t,F).
\]
This would make $DF$ algebraic over $\mathbb{R}(t)$, a contradiction.
\end{proof}

Combining Corollary~\ref{noarc} with the Pila--Wilkie theorem \cite[Theorem~1.9]{PW}, using the definability argument of \cite[Lemma~2.13]{Jeon}, we obtain
\[
\#\{x\in\Omega_I(R_M)\cap\mathbb{Q}^{2|I|}:V_I(x)=v,\ H(x)\le T\}
=O_{M,\varepsilon}(T^\varepsilon)
\]
for every $T\ge1$ and $\varepsilon>0$, uniformly in $v\in\mathbb{R}$ and nonempty $I$, where $H(x)$ denotes the maximum of the absolute numerators and denominators of the coordinates of $x$ in lowest terms. In particular, this extends the counting result of Jeon and the author to the multi-cusped setting. In the following sections, we develop a different argument to strengthen this estimate to a uniform bound for integral filling coefficients.

\section{A uniform bound on a volume level}\label{bandcount}

Let $I$ be the set of cusps with finite filling coefficients. We vary the pairs $x_j=(p_j,q_j)$ on a nonempty subset $S\subseteq I$, fix sufficiently long finite pairs on $I\setminus S$, and leave the cusps outside $I$ complete. Fix an integer $A\ge2$. We shall bound the number of integral tuples $x=(x_j)_{j\in S}$ satisfying
\[
t^{-1}\le\|x_j\|_2\le t^{-A}\qquad \text{for all } j\in S,
\]
and
\[
V_I\bigl(x,(p_j,q_j)_{j\in I\setminus S}\bigr)=v,
\]
where $\|\cdot\|_2$ denotes the Euclidean norm. The bound is to hold for all sufficiently small $t>0$, uniformly in $t$, $v$ and the fixed filling coefficients. Write $N=2|S|$ for the number of varying real coefficients.

To illustrate the counting argument, suppose first that $M$ has exactly one cusp, so that $N=2$ and there are no complementary filling data. Let $E$ be a finite set of integral pairs $(p,q)$ satisfying the above conditions. Using the determinant method, we first obtain a nonzero polynomial $P(p,q)$ of degree at most $d_1$ vanishing on $E$, where $d_1$ is independent of $E$, $t$ and $v$. By taking successive partial derivatives of $P$, we can cover its zero set by at most $d_1$ pieces of the form
\[
Q(p,q)=0,\qquad \frac{\partial Q}{\partial p}(p,q)\ne0,
\]
after interchanging $p$ and $q$ if necessary, with $\deg Q\le d_1$. Near each point of such a piece, the equation defines $p$ as a real analytic algebraic function of $q$. By Corollary~\ref{noarc}, the volume cannot be constant along this local curve. After complexification, the volume level on the curve has local dimension zero. On each piece, a second application of the determinant method gives a nonzero polynomial in $q$ of degree at most $d_2$ vanishing at the remaining coefficient values. Both $d_2$ and the cutoff for $t$ must be uniform over all polynomials $Q$ of degree at most $d_1$. There are then at most $d_2$ choices for $q$, and for each such choice at most $d_1$ choices for $p$ on the given piece. Summing over the pieces gives $\#E\le d_1^2d_2$.

For a general cusped manifold, an additional uniformity requirement arises from the complementary filling data: the bounds must be independent of the fixed filling coefficients and must also allow complementary cusps to remain complete. This requirement is present even when only one cusp is varied and the above two-step argument still applies.

When several cusps are varied, we repeat the polynomial construction until no free coefficient coordinates remain. Since each new equation involves only the remaining free coordinates, the successive equations form a triangular system after a suitable reordering of the coordinates. Corollary~\ref{noarc} ensures a dimension drop on every regular local branch of this system. To repeat the argument, the degree bound and the scale cutoff at each stage must be independent of the coefficients of the previously obtained polynomials. We achieve this uniformity by placing all triangular systems of a given degree bound in a single analytic family with a compact parameter set.

\subsection{Mixed meridian coordinates and filling coefficients}

At a cusp with finite filling coefficients $(p_j,q_j)\ne0$, define the \emph{reciprocal coefficient norm} $r_j$ and \emph{coefficient direction} $(P_j,Q_j)$ by
\[
r_j=\frac{1}{\sqrt{p_j^2+q_j^2}},\qquad (P_j,Q_j)=r_j(p_j,q_j).
\]
At a complete cusp, set $r_j=0$ and choose $(P_j,Q_j)=(1,0)$. In both cases, the direction lies on the unit circle $S^1\subset\mathbb{R}^2$, and the filling equation takes the form
\[
P_j u_j+Q_jv_j(u)=2\pi i r_j.
\]
We call this the \emph{normalized filling equation}. When $r_j=0$, any unit direction gives $u_j=v_j(u)=0$, since $v_j(u)=u_jh_j(u)$ and $\operatorname{Im}h_j(u)>0$.

To interpolate in the meridian coordinates at the varying cusps while keeping the complementary filling data fixed, we prescribe the meridian logarithms on $S$ and impose the normalized filling equations on $S^c$.

\begin{lemma}\label{mixed}
There exist $\rho,\delta>0$ and an open ball $B$ centered at zero with $\overline B\subset O$ such that, for every $S\subseteq\{1,\ldots,n\}$ and every
\[
\begin{aligned}
z&\in D_S=\{z\in\mathbb{C}^S:\|z\|_\infty<\rho\},\\
\alpha&\in K_S=(S^1\times[0,\delta])^{S^c},
\end{aligned}
\]
where $\alpha=((P_j,Q_j),r_j)_{j\in S^c}$, there is a unique $u\in B$ satisfying
\[
\begin{aligned}
u_j&=z_j &&\text{for all } j\in S,\\
P_j u_j+Q_jv_j(u)&=2\pi i r_j &&\text{for all } j\in S^c.
\end{aligned}
\]
The resulting map $\mathcal L_S:D_S\times K_S\to B$ extends holomorphically to an open neighborhood of $D_S\times K_S$, with $P_j,Q_j,r_j$ regarded as independent complex variables.
\end{lemma}

\begin{proof}
For each $S\subseteq\{1,\ldots,n\}$, define a holomorphic map $\Phi_S:O\times\mathbb{C}^S\times\mathbb{C}^{3|S^c|}\to\mathbb{C}^n$ by
\[
(\Phi_S(u,z,\alpha))_j=
\begin{cases}
u_j-z_j & j\in S,\\
P_ju_j+Q_jv_j(u)-2\pi i r_j & j\in S^c.
\end{cases}
\]
For every $(z,\alpha)$ in the compact set
\[
C_S=\{0\}\times(S^1\times\{0\})^{S^c},
\]
we have $\Phi_S(0,z,\alpha)=0$. The Jacobian of $\Phi_S$ with respect to $u$ at $(0,z,\alpha)$ is diagonal, with entries $1$ on $S$ and $P_j+Q_j\tau_j$ on $S^c$. These entries are nonzero since $\operatorname{Im}\tau_j>0$.

By the holomorphic implicit function theorem, each point of $C_S$ has an open parameter neighborhood $U$ on which there is a holomorphic solution of $\Phi_S=0$, unique in some neighborhood $B_U$ of $u=0$. Choose a finite subcover of $C_S$ by these neighborhoods $U$, and take a common ball $B$ centered at zero with $\overline B\subset O$ and contained in all the corresponding $B_U$. Restrict each $U$ to the open subset on which its solution takes values in $B$. These subsets still cover $C_S$, and the solutions agree on overlaps by uniqueness in $B$.

By compactness, their union contains $D_S\times K_S$ for sufficiently small $\rho,\delta>0$, giving the required solution map and its holomorphic extension. Since there are finitely many subsets $S$, we can choose $B,\rho,\delta$ independently of $S$.
\end{proof}

For fixed $\alpha\in K_S$, define
\[
W_\alpha(z)=W(\mathcal L_S(z,\alpha)).
\]
By Lemma~\ref{mixed}, this function is real analytic in the real and imaginary parts of $z$ and jointly real analytic in the complementary parameters. We assume $\delta<1/R_M$, so that all finite complementary coefficient pairs have norm greater than $R_M$.

In terms of the reciprocal coefficient norms, the range of filling coefficients under consideration is
\[
t^A\le r_j\le t\qquad \text{for all } j\in S,\qquad 0<t<1,
\]
which we call a \emph{band}. For a solution of the normalized filling equations at all cusps, we have
\begin{equation}\label{area}
u_j=\frac{2\pi i r_j}{P_j+Q_jh_j(u)},\qquad
J_j=\operatorname{Im}(\overline{u_j}v_j)=
\frac{4\pi^2r_j^2\operatorname{Im}h_j(u)}{|P_j+Q_jh_j(u)|^2}.
\end{equation}
By Lemma~\ref{positivity} and compactness of $\overline B\times S^1$, both $\operatorname{Im}h_j(u)$ and $|P_j+Q_jh_j(u)|$ are bounded above and away from zero. Hence there exist constants $C',c,C>0$ such that
\[
|u_j|\le C'r_j,\qquad c r_j^2\le J_j\le C r_j^2.
\]
In particular, $\|z\|_\infty\le C't$ on the band.

Recall from \eqref{cramer} that the filling coefficients at each $j\in S$ are recovered by
\[
(p_j,q_j)=\frac{2\pi(-\operatorname{Re}v_j,\operatorname{Re}u_j)}{J_j}.
\]
To express all the varying filling coefficients with a common denominator, evaluate the logarithms at $u=\mathcal L_S(z,\alpha)$ and define the real analytic functions
\begin{equation}\label{frac}
\begin{aligned}
h(z,\alpha)&=\prod_{j\in S}J_j,\\
(g_{j,1},g_{j,2})(z,\alpha)&=
2\pi(-\operatorname{Re}v_j,\operatorname{Re}u_j)
\prod_{k\in S\setminus\{j\}}J_k.
\end{aligned}
\end{equation}
Put $g=(g_{j,1},g_{j,2})_{j\in S}$, in the same order as the filling coefficient pairs, and define
\[
Q_\alpha(z)=\frac{g(z,\alpha)}{h(z,\alpha)}
\]
wherever $h(z,\alpha)\ne0$. For a filling in the band, we thus have
\[
x=Q_\alpha(z),\qquad \|z\|_\infty\le C't,\qquad
h(z,\alpha)\ge c^{|S|}t^{2A|S|}.
\]
In particular, $h^d$ is a common positive denominator for all monomials in the filling coefficients of total degree at most $d$.

For complex interpolation, we identify $\mathbb{C}^S$ with $\mathbb{R}^N$ by
\[
\iota:\mathbb{C}^S\to\mathbb{R}^N,\qquad
\iota(z)=((\operatorname{Re}z_j,\operatorname{Im}z_j))_{j\in S},
\]
and denote the complexification of these real coordinates by $\xi\in\mathbb{C}^N$. Write $g_\alpha^{\mathbb{C}},h_\alpha^{\mathbb{C}},W_\alpha^{\mathbb{C}}$ for the holomorphic extensions in $\xi$, so that
\[
(g_\alpha^{\mathbb{C}},h_\alpha^{\mathbb{C}},W_\alpha^{\mathbb{C}})(\iota(z))
=(g(z,\alpha),h(z,\alpha),W_\alpha(z)).
\]
By Lemma~\ref{mixed}, the functions $g$, $h$ and $W_\alpha$ are jointly real analytic on an open real neighborhood of $\{0\}\times K_S$. Their local complexifications therefore agree on overlaps by uniqueness and depend holomorphically on the complexified complementary parameters. By compactness of $K_S$, we may choose a common neighborhood of zero in $\mathbb{C}^N$ and a complex neighborhood of $K_S$ on whose product the extensions are holomorphic and uniformly bounded. Where $h_\alpha^{\mathbb{C}}\ne0$, set
\[
Q_\alpha^{\mathbb{C}}=\frac{g_\alpha^{\mathbb{C}}}{h_\alpha^{\mathbb{C}}}.
\]

For $S\subseteq I$ and $\alpha\in K_S$ with $r_j>0$ precisely for $j\in I\setminus S$, define the map inserting the fixed finite filling coefficients by
\[
i_\alpha:\Omega_S(R_M)\to\Omega_I(R_M),\qquad
(i_\alpha(x))_j=
\begin{cases}
x_j & j\in S,\\
(P_j,Q_j)/r_j & j\in I\setminus S.
\end{cases}
\]
Define the real analytic map
\[
U_\alpha=\operatorname{pr}_S\circ u_I\circ i_\alpha:\Omega_S(R_M)\to\mathbb{C}^S,
\]
where $\operatorname{pr}_S(u)=(u_j)_{j\in S}$.

By continuity of $e^{-1}$ at the complete assignment, we may decrease $\delta$ so that, for all $\alpha\in K_S$ and all sufficiently small $t>0$, every filling vector $x$ in the band satisfies $u_I(i_\alpha(x))\in B$ and $U_\alpha(x)\in D_S$, uniformly in $\alpha$. Fix such $\alpha$ and $t$, take a filling vector $x_0$ in the band, and put $z_0=U_\alpha(x_0)$.

\begin{lemma}\label{mixedinverse}
The maps $U_\alpha$ and $Q_\alpha$ are inverse to each other on neighborhoods of $x_0$ and $z_0$, respectively. Moreover, near $x_0$,
\[
\mathcal L_S(U_\alpha(x),\alpha)=u_I(i_\alpha(x)).
\]
\end{lemma}

\begin{proof}
For $x$ near $x_0$, the meridian vector $u_I(i_\alpha(x))$ satisfies the equations of Lemma~\ref{mixed} with $z=U_\alpha(x)$. Uniqueness gives the displayed identity. The coefficient recovery formula then gives
\[
Q_\alpha(U_\alpha(x))=x.
\]
Since both maps are real analytic and their domains have the same real dimension $N$, the inverse function theorem implies that they are local inverses.
\end{proof}

Let $U_\alpha^{\mathbb{C}}$ denote the holomorphic extension of the real analytic map $x\mapsto\iota(U_\alpha(x))$ near $x_0$. By complexifying the inverse identities in Lemma~\ref{mixedinverse}, we see that $U_\alpha^{\mathbb{C}}$ and $Q_\alpha^{\mathbb{C}}$ are inverse on complex neighborhoods of $x_0$ and $\iota(z_0)$.

For fixed complementary data $\alpha$, define
\[
V_\alpha=V_I\circ i_\alpha:\Omega_S(R_M)\to\mathbb{R}.
\]
By Lemma~\ref{mixedinverse} and the definitions of $V_I$ and $W_\alpha$, we have
\[
V_\alpha(x)
=W(u_I(i_\alpha(x)))
=W(\mathcal L_S(U_\alpha(x),\alpha))
=W_\alpha(U_\alpha(x))
\]
near every filling vector in the band.

Throughout the remainder of this section, we take $t>0$ sufficiently small that the preceding constructions apply uniformly for $\alpha\in K_S$. Define
\[
\mathcal F_{\alpha,v}(t)=
\left\{
x\in\Omega_S(R_M):
t^{-1}\le\|x_j\|_2\le t^{-A}\ \text{for all } j\in S,\quad V_\alpha(x)=v
\right\}.
\]

\subsection{Triangular systems and the dimension of volume fibers}

At each step of the counting argument, we impose a polynomial equation on the remaining free coefficient coordinates and eliminate one of them on a regular part of its zero set. Retaining the previous equations allows us to apply Corollary~\ref{noarc} at every step.

For integers $0\le r\le N$ and $D\ge0$, let $\mathcal T_{r,D}$ denote the set of \emph{triangular systems} consisting of an ordering
\[
(y_1,\ldots,y_{N-r},x'_1,\ldots,x'_r)
\]
of the original $N$ coefficient coordinates, together with polynomials
\[
P_i\in\mathbb{R}[y_i,\ldots,y_{N-r},x'_1,\ldots,x'_r],
\qquad \deg P_i\le D
\]
for $1\le i\le N-r$. For such a system $\mathcal P$, write $y=(y_1,\ldots,y_{N-r})$ and call $x'=(x'_1,\ldots,x'_r)$ its \emph{free coordinates}. Define the \emph{regular locus} of $\mathcal P$ by
\[
\mathcal R(\mathcal P)=
\left\{
x\in\mathbb{R}^N:
P_i(x)=0,\quad
\frac{\partial P_i}{\partial y_i}(x)\ne0
\quad\text{for all }1\le i\le N-r
\right\}.
\]
The \emph{free-coordinate projection} is
\[
\operatorname{pr}_{\mathcal P}:\mathbb{R}^N\to\mathbb{R}^r,\qquad
(y,x')\mapsto x'.
\]
We use the same notation for its complex extension. By the \emph{regular branch} through a point of $\mathcal R(\mathcal P)$, we mean the germ of the zero set of $\mathcal P$ at that point. When $r=N$, the system has no equations, its regular locus is $\mathbb{R}^N$, and we may take the projection to be the identity.

\begin{lemma}\label{slices}
Let $x_0\in\mathcal R(\mathcal P)$. Near $x_0$, the common zero set of $\mathcal P$ is an analytic graph over the free coordinates, over both $\mathbb{R}$ and $\mathbb{C}$. If $r>0$, varying one free coordinate and fixing the others at their values at $x_0$ gives a nonconstant real algebraic arc.
\end{lemma}

\begin{proof}
Write $x_0=(y_0,x'_0)$. The Jacobian $(\partial P_i/\partial y_j)_{i,j}$ at $x_0$ is triangular with nonzero diagonal. By the holomorphic implicit function theorem, the zero set near $x_0$ is parametrized by
\[
\mathcal G(x')=(\phi(x'),x'),
\]
where $\phi$ is holomorphic near $x'_0$ in $\mathbb{C}^r$. Complex conjugation and uniqueness imply that $\mathcal G$ takes real values on the real slice.

Suppose $r>0$. Fix all but one of the free coordinates at their values at $x'_0$ and denote the remaining coordinate by $\tau$. For $i=N-r,\ldots,1$, substitution of the later coordinate germs into $P_i$ gives a polynomial in $y_i$ over the field generated by $\mathbb{R}(\tau)$ and those germs. This polynomial is nonzero because $\partial P_i/\partial y_i(x_0)\ne0$. It follows successively that every coordinate germ is algebraic over $\mathbb{R}(\tau)$. Since $\tau$ itself is a coordinate, the resulting arc is nonconstant.
\end{proof}

For a complex analytic set $Y$ and a point $z\in Y$, the \emph{local dimension} $\dim_zY$ is the maximum of the dimensions of the irreducible germs of $Y$ at $z$.

\begin{prop}\label{dimdrop}
Let $\mathcal P$ be a triangular system with $r>0$ free coordinates and let $x_0\in\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P)$. Put $z_0=U_\alpha(x_0)$ and $\xi_0=\iota(z_0)$. In a sufficiently small complex neighborhood of $\xi_0$ on which $h_\alpha^{\mathbb{C}}\ne0$, the analytic set defined by
\[
P_i(Q_\alpha^{\mathbb{C}}(\xi))=0
\quad\text{for all }1\le i\le N-r,
\qquad W_\alpha^{\mathbb{C}}(\xi)=v
\]
has local complex dimension at most $r-1$ at $\xi_0$.
\end{prop}

\begin{proof}
Let $\mathcal G$ be the graph parametrization near $x_0$ given by Lemma~\ref{slices}. By Lemma~\ref{mixedinverse}, the regular branch in complexified meridian coordinates is parametrized by $x'\mapsto U_\alpha^{\mathbb{C}}(\mathcal G(x'))$, with inverse $\operatorname{pr}_{\mathcal P}\circ Q_\alpha^{\mathbb{C}}$. Thus the analytic set in question is locally isomorphic to the zero set of the holomorphic function
\[
\Psi(x')=W_\alpha^{\mathbb{C}}(U_\alpha^{\mathbb{C}}(\mathcal G(x')))-v
\]
near $x'_0=\operatorname{pr}_{\mathcal P}(x_0)$. By Lemma~\ref{mixedinverse} and the definitions of the volume functions, for real $x'$ near $x'_0$ we have
\[
\Psi(x')=V_\alpha(\mathcal G(x'))-v
=V_I(i_\alpha(\mathcal G(x')))-v.
\]

Suppose that $\Psi$ vanishes identically. Let $e_1=(1,0,\ldots,0)\in\mathbb{R}^r$. By Lemma~\ref{slices}, the curve
\[
\gamma(\tau)=\mathcal G(x'_0+\tau e_1)
\]
for real $\tau$ near zero is a nonconstant real algebraic arc through $x_0$. Since $i_\alpha$ merely inserts constant coordinates, $i_\alpha\circ\gamma$ is also a nonconstant real algebraic arc. It lies in $\Omega_I(R_M)$ for sufficiently small $|\tau|$, and
\[
V_I(i_\alpha(\gamma(\tau)))=v+\Psi(x'_0+\tau e_1)=v.
\]
This contradicts Corollary~\ref{noarc}. Hence $\Psi$ is a nonzero holomorphic germ in $r$ variables, and its zero set has dimension at most $r-1$.
\end{proof}

For a fixed degree bound $D$ on the previous polynomials, the degree bound for the next polynomial must be independent of their individual coefficients. For this purpose, we construct a complex analytic family whose fibers agree locally with the analytic sets of Proposition~\ref{dimdrop} at the regular band points. The family is parametrized by the complementary filling data, the volume level and the normalized polynomial coefficients, and is defined even where the common denominator vanishes.

Write $B(0,R)$ for the open ball of radius $R$ centered at zero with respect to the infinity norm. Choose $R>0$ sufficiently small and a complex open neighborhood $\mathcal U$ of $K_S$ such that $g_\alpha^{\mathbb{C}}(\xi)$, $h_\alpha^{\mathbb{C}}(\xi)$ and $W_\alpha^{\mathbb{C}}(\xi)$ are jointly holomorphic in $(\xi,\alpha)$ on $B(0,2R)\times\mathcal U$ and uniformly bounded on $B(0,2R)\times K_S$.

\begin{lemma}\label{compactfamily}
Fix integers $1\le r\le N$ and $D\ge0$. There exist an integer $p\ge1$, an open set $\Lambda\subset\mathbb{C}^p$, a compact subset $K\subset\Lambda$, and a complex analytic subset $X\subset B(0,2R)\times\Lambda$ with the following property. For every $\alpha\in K_S$, $v\in\mathbb{R}$ and $\mathcal P\in\mathcal T_{r,D}$, there exists $\lambda\in K$ such that, for all sufficiently small $t>0$ and every $x\in\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P)$, we have
\[
\xi_x=\iota(U_\alpha(x))\in X_\lambda,\qquad
\dim_{\xi_x}X_\lambda\le r-1,
\]
where $X_\lambda=\{\xi\in B(0,2R):(\xi,\lambda)\in X\}$. The cutoff for $t$ is independent of $\alpha$, $v$ and $\mathcal P$.
\end{lemma}

\begin{proof}
Write each polynomial in the original $N$ coefficient coordinates as
\[
P_i(x)=\sum_{|\nu|\le D}a_{i,\nu}x^\nu,
\]
where $\nu\in\mathbb{Z}_{\ge0}^N$, $|\nu|=\sum_{j=1}^N\nu_j$ and $x^\nu=\prod_{j=1}^N x_j^{\nu_j}$.
Normalize its coefficients by setting
\[
\widehat P_i(x)=
\frac{P_i(x)}{1+\sum_{|\nu|\le D}|a_{i,\nu}|}
=\sum_{|\nu|\le D}c_{i,\nu}x^\nu.
\]
This normalization preserves the zero set and the regularity condition, and gives $|c_{i,\nu}|\le1$.

By the uniform bound on $W_\alpha^{\mathbb{C}}$, there is a closed bounded interval $J\subset\mathbb{R}$ containing all values of $V_\alpha$ on the bands for sufficiently small $t>0$ and all $\alpha\in K_S$. Put
\[
p=3|S^c|+1+(N-r)\binom{N+D}{N}
\]
and define the compact set
\[
K=K_S\times J\times
\overline{\mathbb D}^{(N-r)\binom{N+D}{N}}
\subset\mathbb{C}^p,
\]
where $\overline{\mathbb D}$ is the closed unit disc in $\mathbb{C}$. Write $\lambda=(\alpha,v,(c_{i,\nu}))$, with $c_{i,\nu}$ regarded as independent complex parameters.

Take the open neighborhood
\[
\Lambda=\mathcal U\times\mathbb{C}\times
\mathbb{C}^{(N-r)\binom{N+D}{N}}
\]
of $K$ and define $X\subset B(0,2R)\times\Lambda$ by the holomorphic equations
\begin{equation}\label{countfiber}
\begin{aligned}
\sum_{|\nu|\le D}c_{i,\nu}
(g_\alpha^{\mathbb{C}}(\xi))^\nu
(h_\alpha^{\mathbb{C}}(\xi))^{D-|\nu|}
&=0
\quad\text{for all }1\le i\le N-r,\\
W_\alpha^{\mathbb{C}}(\xi)&=v.
\end{aligned}
\end{equation}

For $v\in J$, choose $\lambda=(\alpha,v,(c_{i,\nu}))\in K$ using the normalized coefficients of $\mathcal P$. Where $h_\alpha^{\mathbb{C}}\ne0$, the $i$-th polynomial expression in \eqref{countfiber} equals
\[
(h_\alpha^{\mathbb{C}})^D
\widehat P_i(Q_\alpha^{\mathbb{C}}).
\]
For sufficiently small $t>0$, every $x\in\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P)$ satisfies $\|\xi_x\|_\infty<2R$ and $h_\alpha^{\mathbb{C}}(\xi_x)\ne0$. Consequently, $\xi_x\in X_\lambda$, and $X_\lambda$ has at $\xi_x$ the same germ as the analytic set in Proposition~\ref{dimdrop}. Applying that proposition gives $\dim_{\xi_x}X_\lambda\le r-1$. For $v\notin J$, the set $\mathcal F_{\alpha,v}(t)$ is empty, so the conclusion holds for any $\lambda\in K$.
\end{proof}

\subsection{Approximation on the shrinking meridian ball}

Fix a triangular system, complementary data and a volume level. Although the regular band points may lie on different local branches of the system, their meridian coordinates belong to a single analytic fiber by Lemma~\ref{compactfamily}.

To find a nonzero polynomial of degree at most $d$ vanishing on the projections of these points to the $r$ free coordinates, we use the determinant method of Bombieri and Pila \cite[Main Lemma]{BP}; see also Jeon and the author \cite[\S6.1, (6.1)]{JO}. Put
\[
J_d=\{\nu\in\mathbb{Z}_{\ge0}^r:|\nu|\le d\},
\qquad m=\#J_d=\binom{r+d}{r}.
\]
For a finite set of projected coefficient vectors $x^{(1)},\ldots,x^{(k)}\in\mathbb{R}^r$, consider the monomial evaluation matrix
\[
\bigl((x^{(i)})^\nu\bigr)_{1\le i\le k,\ \nu\in J_d}.
\]
If the vectors are integral and the determinant of every $m\times m$ submatrix of the evaluation matrix has absolute value less than one, then all these determinants vanish. The columns are therefore linearly dependent, and a nontrivial linear relation among them gives the required polynomial.

After clearing denominators, the monomials in the free filling coefficients become holomorphic functions of the meridian coordinates. By Lemma~\ref{compactfamily}, the fiber has local dimension at most $r-1$ at the points under consideration. The decomposition theorem of Binyamini and Novikov allows us to approximate these functions to order $\ell$ using a common set of $O((\ell+1)^{r-1})$ monomials. Since the evaluation matrix has $\binom{r+d}{r}$ columns, taking $\ell$ proportional to $d$ makes the dimension of the approximation space smaller than the number of columns for sufficiently large $d$.

Write $B_2(0,R)$ for the open Euclidean ball in $\mathbb{C}^N$, in contrast to the infinity-norm ball $B(0,R)$. For a complex-valued function $f$ on a domain $D$, put
\[
\|f\|_D=\sup_{z\in D}|f(z)|.
\]
For a set of exponents $\mathcal A\subset\mathbb{Z}_{\ge0}^N$, write
\[
\mathcal A^{\le\ell}=\{\beta\in\mathcal A:|\beta|\le\ell\}.
\]

For a complex analytic set $Y$, denote by $Y^{\le s}$ the union of its irreducible components of dimension at most $s$. In particular,
\[
\dim_zY\le s\quad\Longrightarrow\quad z\in Y^{\le s}.
\]

In the work of Jeon and the author \cite[Theorem~5.4 and the proof of Claim~6.3]{JO}, strong parametrizations of definable families were used to obtain uniform determinant estimates. Here we replace strong parametrization by the complex analytic decomposition method of Binyamini and Novikov. We use the following specialization of their decomposition theorem \cite[Proposition~7]{BN}, with the center fixed at zero and the domains of approximation restricted to Euclidean balls.

\begin{theorem}[Binyamini--Novikov {\cite[\S\S2.2--2.3, Definition~4, (20)--(22), Proposition~7(1)--(3)]{BN}}]\label{bnball}
Let $R>0$, let $\Lambda\subset\mathbb{C}^p$ be open, let $K\subset\Lambda$ be compact, and let $Y\subset B_2(0,R)\times\Lambda$ be a complex analytic subset. Fix an integer $s\ge0$ and write $Y_\lambda=\{z:(z,\lambda)\in Y\}$. There exist $0<\rho<R$, $C_{\mathrm{dec}}>0$, an integer $H\ge1$, and a finite list of pairs $(U_\kappa,\mathcal A_\kappa)$, where $U_\kappa:\mathbb{C}^N\to\mathbb{C}^N$ is unitary and $\mathcal A_\kappa\subset\mathbb{Z}_{\ge0}^N$, with the following properties:
\begin{enumerate}
\item For every $\kappa$ and every integer $\ell\ge0$,
\[
\#\mathcal A_\kappa^{\le\ell}\le H(\ell+1)^s.
\]
\item For each $\lambda\in K$ there is an index $\kappa$ such that every bounded holomorphic function $f$ on $B_2(0,2R)$ admits coefficients $c_\beta\in\mathbb{C}$ satisfying
\[
f(z)=\sum_{\beta\in\mathcal A_\kappa}
c_\beta(U_\kappa z)^\beta
\qquad\text{for all }z\in Y_\lambda^{\le s}\cap B_2(0,\rho).
\]
The series converges there, and each term satisfies
\[
\sup_{z\in B_2(0,\rho)}
|c_\beta(U_\kappa z)^\beta|
\le C_{\mathrm{dec}}\|f\|_{B_2(0,2R)}.
\]
\end{enumerate}
\end{theorem}

Apply \cite[Proposition~7]{BN} with center zero, ambient domain $B_2(0,R)$, compact parameter set $K$ and dimension bound $s$. This gives finitely many coordinate systems $U_\kappa$, exponent sets $\mathcal A_\kappa$ and corresponding neighborhoods $\Delta_\kappa=\Delta'_\kappa$ of zero contained in $B_2(0,R)$, in the notation of \cite[Definition~4]{BN}. Since the center is zero, the coordinate transformations $U_\kappa$ are linear and unitary.

Choose $\rho>0$ sufficiently small that $\overline{B_2(0,2\rho)}\subset\Delta_\kappa$ for every $\kappa$. Since $\overline{\Delta'_\kappa}\subset B_2(0,2R)$, every holomorphic function on $B_2(0,2R)$ satisfies the domain condition of \cite[Definition~4]{BN}. Restricting the expansion in \cite[(20)]{BN} to $Y_\lambda^{\le s}\cap B_2(0,\rho)$ gives the asserted series representation. The term estimate follows from \cite[(21)]{BN} by taking the maximum of the finitely many decomposition constants. The same estimate on $B_2(0,2\rho)$, together with homogeneity, ensures absolute and uniform convergence on $B_2(0,\rho)$.

By \cite[Proposition~7(2), (22)]{BN}, for each $\mathcal A_\kappa$ there are integers $0\le d_\kappa\le s$ and $e_\kappa\ge1$ such that $\#\mathcal A_\kappa\le e_\kappa$ if $d_\kappa=0$, and otherwise
\[
\begin{aligned}
\#\mathcal A_\kappa^{\le\ell}
\le e_\kappa\sum_{j=0}^\ell
\binom{j+d_\kappa-1}{d_\kappa-1}=e_\kappa\binom{\ell+d_\kappa}{d_\kappa}
\le e_\kappa(\ell+1)^s.
\end{aligned}
\]
Taking $H=\max_\kappa e_\kappa$ gives the required bound.

\begin{prop}\label{interp}
Let $R>0$, let $K\subset\Lambda\subset\mathbb{C}^p$ with $K$ compact and $\Lambda$ open, and let $X\subset B(0,2R)\times\Lambda$ be a complex analytic subset with fibers $X_\lambda=\{z:(z,\lambda)\in X\}$. For each integer $s\ge0$, there exist an integer $H\ge1$ and $\varepsilon>0$ with the following property. For every integer $\ell\ge0$ there exists $C_\ell>0$ such that, whenever $\lambda\in K$, $0<t<\varepsilon$, $m\ge1$, and $z_1,\ldots,z_m\in X_\lambda$ satisfy
\[
\|z_i\|_\infty\le t,\qquad \dim_{z_i}X_\lambda\le s
\quad\text{for all }1\le i\le m,
\]
there exists a complex subspace $L\subset\mathbb{C}^m$ with $\dim_{\mathbb{C}}L\le H(\ell+1)^s$ such that every bounded holomorphic function $f$ on $B(0,2R)$ admits a vector $v_f\in L$ satisfying
\[
\big\|(f(z_i))_{i=1}^m-v_f\big\|_\infty
\le C_\ell\|f\|_{B(0,2R)}t^{\ell+1}.
\]
\end{prop}

\begin{proof}
Apply Theorem~\ref{bnball} to the restriction
\[
Y=X\cap(B_2(0,R)\times\Lambda).
\]
Fix the resulting constants and finite list, and put $\varepsilon=\rho/(2\sqrt N)$. Given $\lambda\in K$, choose the index $\kappa$ supplied by Theorem~\ref{bnball}. For $0<t<\varepsilon$, we have
\[
\|z_i\|_2\le\sqrt N\,t<\frac{\rho}{2},
\qquad \dim_{z_i}Y_\lambda=\dim_{z_i}X_\lambda\le s.
\]
In particular, every $z_i$ belongs to $Y_\lambda^{\le s}$.

Define
\[
w_\beta=((U_\kappa z_i)^\beta)_{i=1}^m,
\qquad
L=\operatorname{span}_{\mathbb{C}}
\{w_\beta:\beta\in\mathcal A_\kappa^{\le\ell}\}.
\]
Then $\dim_{\mathbb{C}}L\le H(\ell+1)^s$, and the choice of $L$ is independent of $f$. Since $B_2(0,2R)\subset B(0,2R)$, the theorem applies to every bounded holomorphic function $f$ on $B(0,2R)$. Write
\[
(f(z_i))_{i=1}^m
=\sum_{\beta\in\mathcal A_\kappa}c_\beta w_\beta,
\qquad
v_f=\sum_{\beta\in\mathcal A_\kappa^{\le\ell}}
c_\beta w_\beta\in L.
\]

Put $q=\sqrt N\,t/\rho<1/2$. By homogeneity and the term estimate of Theorem~\ref{bnball},
\[
\|c_\beta w_\beta\|_\infty
\le C_{\mathrm{dec}}\|f\|_{B(0,2R)}q^{|\beta|}.
\]
Consequently,
\[
\begin{aligned}
\big\|(f(z_i))_{i=1}^m-v_f\big\|_\infty
&\le C_{\mathrm{dec}}\|f\|_{B(0,2R)}
\sum_{\substack{\beta\in\mathcal A_\kappa\\|\beta|>\ell}}
q^{|\beta|}\\
&\le C_{\mathrm{dec}}\|f\|_{B(0,2R)}
(2q)^{\ell+1}
\sum_{\beta\in\mathbb{Z}_{\ge0}^N}2^{-|\beta|}\\
&=2^NC_{\mathrm{dec}}\|f\|_{B(0,2R)}
(2q)^{\ell+1}.
\end{aligned}
\]
Taking $C_\ell=2^NC_{\mathrm{dec}}(2\sqrt N/\rho)^{\ell+1}$ gives the desired estimate.
\end{proof}

\subsection{Determinant estimates in filling coordinates}

By \eqref{frac}, the free filling coefficients of a point in the band are recovered as quotients of bounded holomorphic functions evaluated at meridian coordinates of size $O(t)$. The denominator, however, may tend to zero as $t$ tends to zero. We use Proposition~\ref{interp} to estimate the determinant after clearing denominators, and show that the resulting bound compensates for the loss from division by the denominator.

In the proof of Claim~6.3 in \cite{JO}, a change of filling coordinates was used to bring the volume levels into a bounded region. Here we exploit the convergence of the meridian coordinates to zero in estimating determinants formed in the original filling coordinates.

\begin{lemma}\label{det}
Let $X\subset B(0,2R)\times\Lambda$ and $K\subset\Lambda$ be as in Proposition~\ref{interp}. Fix integers $r\ge1$ and $b\ge0$, and fix $M,\eta>0$. There exist an integer $d\ge1$ and $t_0>0$ with the following property.

Put $m=\binom{r+d}{r}$. For $\lambda\in K$ and $0<t<t_0$, let $z_1,\ldots,z_m\in X_\lambda\cap\mathbb{R}^N$ satisfy
\[
\|z_i\|_\infty\le t,\qquad \dim_{z_i}X_\lambda\le r-1
\qquad\text{for all }1\le i\le m.
\]
Let $h,g_1,\ldots,g_r$ be holomorphic functions on $B(0,2R)$ satisfying
\[
\max\{\|h\|_{B(0,2R)},\|g_1\|_{B(0,2R)},\ldots,\|g_r\|_{B(0,2R)}\}\le M.
\]
Suppose that these functions take real values at each $z_i$ and that
\[
|h(z_i)|\ge\eta t^b
\qquad\text{for all }1\le i\le m.
\]
Then the vectors
\[
x_i=\frac{(g_1(z_i),\ldots,g_r(z_i))}{h(z_i)}
\in\mathbb{R}^r
\]
satisfy
\[
\left|\det(x_i^\nu)_{1\le i\le m,\ \nu\in J_d}\right|<1.
\]
\end{lemma}

\begin{proof}
Let $H,\varepsilon$ and $C_\ell$ be the constants from Proposition~\ref{interp} with $s=r-1$. We first derive an estimate for integers $d\ge1$ and $\ell\ge0$ satisfying
\[
h_0:=H(\ell+1)^{r-1}<m:=\binom{r+d}{r},
\]
and for $0<t<\min\{1,\varepsilon\}$. The degrees $d$ and $\ell$ will be chosen at the end of the proof.

Write $T=(x_i^\nu)_{i,\nu}$ and $\Delta=\det T$, using a fixed ordering of $J_d$. For each $\nu\in J_d$, define
\[
f_\nu=h^{d-|\nu|}\prod_{j=1}^r g_j^{\nu_j},
\]
and let $\widetilde T$ be the evaluation matrix with entries
\[
\widetilde T_{i,\nu}=f_\nu(z_i)=h(z_i)^dT_{i,\nu}.
\]
Then
\[
|\det\widetilde T|
=|\Delta|\prod_{i=1}^m|h(z_i)|^d,
\qquad
\prod_{i=1}^m|h(z_i)|^d\ge\eta^{dm}t^{bdm}.
\]

Each $f_\nu$ is a product of $d$ factors of norm at most $M$, so $\|f_\nu\|_{B(0,2R)}\le M^d$. By Proposition~\ref{interp}, there exists a common subspace $L\subset\mathbb{C}^m$ with $\dim_{\mathbb{C}}L\le h_0$ such that, for every $\nu\in J_d$, we can write
\[
(f_\nu(z_i))_{i=1}^m=v_\nu+e_\nu,
\qquad v_\nu\in L,\qquad
\|e_\nu\|_\infty\le C_\ell M^d t^{\ell+1}.
\]
Since $t<1$, we also have
\[
\|v_\nu\|_\infty
\le M^d+C_\ell M^d t^{\ell+1}
\le(1+C_\ell)M^d.
\]

For $J\subseteq J_d$, let $T_J$ be the matrix whose column indexed by $\nu$ is $v_\nu$ if $\nu\in J$ and $e_\nu$ otherwise. By multilinearity,
\[
\det\widetilde T=\sum_{J\subseteq J_d}\det T_J.
\]
If $|J|>h_0$, the columns belonging to $L$ are linearly dependent, so $\det T_J=0$. Otherwise, writing $j=|J|$ and applying Hadamard's inequality, we obtain
\[
\begin{aligned}
|\det T_J|
&\le\prod_{\nu\in J}\|v_\nu\|_2
\prod_{\nu\in J_d\setminus J}\|e_\nu\|_2\\
&\le(\sqrt m M^d)^m(1+C_\ell)^j
C_\ell^{m-j}t^{(\ell+1)(m-j)}\\
&\le(\sqrt m M^d)^m(1+C_\ell)^m
t^{(\ell+1)(m-h_0)}.
\end{aligned}
\]
Summing over the at most $2^m$ terms and dividing by $\prod_{i=1}^m|h(z_i)|^d$ gives
\begin{equation}\label{detpower}
|\Delta|\le C\eta^{-dm}
t^{(\ell+1)(m-h_0)-bdm},
\end{equation}
where $C=2^m(\sqrt m M^d)^m(1+C_\ell)^m$.

It remains to choose $d$ and $\ell$ so that the exponent of $t$ is positive. Since
\[
\lim_{d\to\infty}
\frac{H(2bd+1)^{r-1}}{\binom{r+d}{r}}=0,
\]
we choose $d$ sufficiently large that this ratio is less than $1/2$, and set $\ell=2bd$. Then $h_0<m/2$, and
\[
(\ell+1)(m-h_0)-bdm
>\frac{(2bd+1)m}{2}-bdm
=\frac{m}{2}>0.
\]
This also covers the case $b=0$, for which $\ell=0$. With these choices of $d$ and $\ell$, all the constants in \eqref{detpower} are fixed. We may therefore choose $t_0>0$ sufficiently small that $t_0\le\min\{1,\varepsilon\}$ and the right-hand side of \eqref{detpower} is less than one for every $0<t<t_0$. The choices of $d$ and $t_0$ are independent of $\lambda$, the points $z_i$ and the functions $h,g_1,\ldots,g_r$.
\end{proof}

At integral coefficient vectors, the determinant in Lemma~\ref{det} is an integer and hence must vanish. The same conclusion holds for real coefficient vectors whenever the determinant is either zero or has absolute value at least one.

\subsection{Successive polynomial equations and uniform counting}

In Section~\ref{thin}, we shall replace the integrality condition by finitely many polynomial inequalities in bounded coordinates. To accommodate the resulting real coefficient vectors, we formulate the counting argument using the following weaker condition.

Let $e\ge0$ be an integer. For a coordinate projection $\operatorname{pr}:\mathbb{R}^N\to\mathbb{R}^k$ with $1\le k\le N$ and an integer $0\le d\le e$, put
\[
J_{k,d}=\{\nu\in\mathbb{Z}_{\ge0}^k:|\nu|\le d\},
\qquad m_{k,d}=\binom{k+d}{k}.
\]
For distinct points $x^{(1)},\ldots,x^{(m_{k,d})}$ in a finite set $E\subset\mathbb{R}^N$, define
\[
\Delta_{\operatorname{pr},d}
(x^{(1)},\ldots,x^{(m_{k,d})})
=\det\left(\operatorname{pr}(x^{(i)})^\nu\right)_{1\le i\le m_{k,d},\ \nu\in J_{k,d}},
\]
where the monomials are taken in a fixed order. We say that $E$ satisfies the \emph{determinant gap through degree $e$} if every such determinant satisfies
\[
\Delta_{\operatorname{pr},d}=0
\qquad\text{or}\qquad
|\Delta_{\operatorname{pr},d}|\ge1.
\]
Every finite set of integral vectors satisfies this condition for all $e$. The condition is inherited by subsets and by coordinate projections.

\begin{lemma}\label{cut}
Fix a nonempty set $S$ of varying cusps, an integer $A\ge2$, and integers $1\le r\le N$ and $D\ge0$. There exist an integer $d\ge1$ and $t_0>0$ with the following property. Let $\mathcal P\in\mathcal T_{r,D}$, $\alpha\in K_S$, $v\in\mathbb{R}$ and $0<t<t_0$, and let
\[
E\subset\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P)
\]
be a finite set. If $E$ satisfies the determinant gap through degree $d$, then $\operatorname{pr}_{\mathcal P}(E)$ is contained in the zero set of a nonzero real polynomial in $r$ variables of degree at most $d$.
\end{lemma}

\begin{proof}
Use the analytic family supplied by Lemma~\ref{compactfamily} for the given $r$ and $D$. The holomorphic functions $h_\alpha^{\mathbb{C}}$ and the components of $g_\alpha^{\mathbb{C}}$ are bounded by a common constant $M>0$ on $B(0,2R)$ for all $\alpha\in K_S$.

For each $x\in E$, put $\xi_x=\iota(U_\alpha(x))$. By Lemma~\ref{compactfamily}, there is a parameter $\lambda\in K$ such that
\[
\xi_x\in X_\lambda,\qquad
\dim_{\xi_x}X_\lambda\le r-1
\qquad\text{for all }x\in E.
\]
Moreover, by Lemma~\ref{mixedinverse},
\[
\operatorname{pr}_{\mathcal P}(x)
=\operatorname{pr}_{\mathcal P}(Q_\alpha^{\mathbb{C}}(\xi_x))
=\frac{\operatorname{pr}_{\mathcal P}(g_\alpha^{\mathbb{C}}(\xi_x))}
{h_\alpha^{\mathbb{C}}(\xi_x)}.
\]
The numerator and denominator take real values at $\xi_x$. By the estimates in \eqref{area} and \eqref{frac}, we have
\[
\|\xi_x\|_\infty\le C't,\qquad
|h_\alpha^{\mathbb{C}}(\xi_x)|\ge c^{|S|}t^{2A|S|}.
\]
Put $c_1=\max\{1,C'\}$ and $\eta=c^{|S|}c_1^{-2A|S|}$. Then
\[
\|\xi_x\|_\infty\le c_1t,\qquad
|h_\alpha^{\mathbb{C}}(\xi_x)|\ge\eta(c_1t)^{2A|S|}.
\]

Apply Lemma~\ref{det} with $b=2A|S|$ and scale $c_1t$, taking $h_\alpha^{\mathbb{C}}$ as the denominator and the $r$ components of $\operatorname{pr}_{\mathcal P}\circ g_\alpha^{\mathbb{C}}$ as the numerators. This gives a degree $d$ and a cutoff for $t$. Choose $t_0>0$ sufficiently small that both Lemmas~\ref{compactfamily} and~\ref{det} apply whenever $0<t<t_0$. The choices of $d$ and $t_0$ are independent of $\alpha$, $v$, $\mathcal P$ and $E$.

Write $F=\operatorname{pr}_{\mathcal P}(E)$ and put $m=\binom{r+d}{r}$. If $\#F<m$, the monomial evaluation matrix on $F$ has rank less than $m$.

If $\#F\ge m$, choose any $m$ distinct points of $F$ and one preimage in $E$ of each of them. By Lemma~\ref{det}, the corresponding monomial evaluation determinant has absolute value less than one. Since $F$ inherits the determinant gap through degree $d$ from $E$, this determinant must vanish. Thus the evaluation matrix again has rank less than $m$.

In either case, a nonzero vector in the kernel of the evaluation matrix gives the coefficients of a nonzero real polynomial of degree at most $d$ vanishing on $F$.
\end{proof}

The polynomial obtained in Lemma~\ref{cut} may have singular zeros. To eliminate another free coordinate while preserving regularity of the triangular system, we cover its zero set by regular parts of polynomial zero sets.

\begin{lemma}\label{derivatives}
Let $P$ be a nonzero real polynomial of degree at most $d$ in $r>0$ variables. Its zero set is covered by at most $d$ sets of the form
\[
\left\{x'\in\mathbb{R}^r:
Q(x')=0,\quad
\frac{\partial Q}{\partial x'_j}(x')\ne0
\right\},
\]
where $Q$ is a polynomial of degree at most $d$ and $1\le j\le r$.
\end{lemma}

\begin{proof}
Starting from $P$, at each step choose a variable with respect to which the partial derivative of the current polynomial is nonzero, and replace the polynomial by that derivative. Since the degree decreases strictly, this process terminates with a nonzero constant after at most $d$ steps. At any zero of $P$, the first polynomial in this sequence having nonzero value is a partial derivative of its vanishing predecessor. The point therefore belongs to one of the stated sets. A nonzero constant polynomial has no zeros.
\end{proof}

We now combine Lemmas~\ref{cut} and~\ref{derivatives} to bound the number of coefficient vectors. Although each new polynomial is obtained in the remaining free coordinates, we continue to count the full vectors, including distinct vectors with the same projection.

\begin{theorem}\label{exact}
Fix a nonempty set $S$ of varying cusps and an integer $A\ge2$. There exist integers $B,e\ge0$ and $t_*>0$ such that, for every $\alpha\in K_S$, $v\in\mathbb{R}$ and $0<t<t_*$, any finite subset $E$ of $\mathcal F_{\alpha,v}(t)$ satisfying the determinant gap through degree $e$ has cardinality at most $B$. In particular, $\mathcal F_{\alpha,v}(t)$ contains at most $B$ integral coefficient vectors.
\end{theorem}

\begin{proof}
We prove the following assertion by induction on the number $r$ of free coordinates, for $0\le r\le N$.

For every integer $D\ge0$, there exist integers $B,e\ge0$ and $t_*>0$ such that, for every $\mathcal P\in\mathcal T_{r,D}$, $\alpha\in K_S$, $v\in\mathbb{R}$ and $0<t<t_*$, every finite set
\[
E\subset\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P)
\]
satisfying the determinant gap through degree $e$ has $\#E\le B$.

Suppose first that $r=0$. There are no free coordinates, and the triangular equations are
\[
P_i(y_i,\ldots,y_N)=0
\qquad\text{for all }1\le i\le N.
\]
At every regular solution, $P_N(y_N)=0$ and $P_N'(y_N)\ne0$, so there are at most $D$ possible values of $y_N$. Once $y_{i+1},\ldots,y_N$ have been fixed, the regularity condition $\partial P_i/\partial y_i\ne0$ at a root ensures that the specialized polynomial in $y_i$ is nonzero. Hence there are at most $D$ possible values of $y_i$. Proceeding from $i=N$ down to $1$, we obtain at most $D^N$ regular solutions when $D>0$. When $D=0$, there are no regular solutions. Thus we may take $B=(D+1)^N$ and $e=0$, with any $t_*>0$ in the range of validity of the preceding geometric constructions.

Now suppose that $r>0$ and that the assertion holds for $r-1$ and every degree bound. Fix $D\ge0$, and choose $d\ge1$ and $t_1>0$ by Lemma~\ref{cut} for $r$ and $D$. Apply the induction hypothesis with $r-1$ free coordinates and degree bound
\[
D'=\max\{D,d\},
\]
obtaining constants $B',e'$ and $t_2>0$. Set
\[
B=dB',\qquad e=\max\{d,e'\},\qquad
t_*=\min\{t_1,t_2\}.
\]

Let $\mathcal P$, $\alpha$, $v$, $t$ and $E$ satisfy the conditions of the induction assertion for these choices of constants. By Lemma~\ref{cut}, there is a nonzero polynomial $P$ in the $r$ free coordinates of degree at most $d$ vanishing on $\operatorname{pr}_{\mathcal P}(E)$. By Lemma~\ref{derivatives}, its zero set is covered by at most $d$ sets
\[
Z_j=\left\{x'\in\mathbb{R}^r:
Q_j(x')=0,\quad
\frac{\partial Q_j}{\partial x'_{k_j}}(x')\ne0
\right\},
\]
where $\deg Q_j\le d$ and $1\le k_j\le r$.

For each such set, put
\[
E_j=\{x\in E:\operatorname{pr}_{\mathcal P}(x)\in Z_j\}.
\]
Append the equation $Q_j=0$ to $\mathcal P$, placing $x'_{k_j}$ immediately after the previously eliminated coordinates in the coordinate ordering. Since $Q_j$ involves only the previous free coordinates, the resulting system $\mathcal P_j$ belongs to $\mathcal T_{r-1,D'}$. The earlier regularity conditions remain valid on $E_j$, and the nonvanishing partial derivative of $Q_j$ gives the new regularity condition. Thus
\[
E_j\subset\mathcal F_{\alpha,v}(t)\cap\mathcal R(\mathcal P_j).
\]
Moreover, $E_j$ satisfies the determinant gap through degree $e'$, since it is a subset of $E$ and $e'\le e$. As $t<t_2$, the induction hypothesis gives $\#E_j\le B'$. The sets $E_j$ cover $E$, and there are at most $d$ of them. Consequently,
\[
\#E\le\sum_j\#E_j\le dB'=B.
\]
This proves the induction step.

Finally, applying the induction assertion with $r=N$, $D=0$ and the empty triangular system proves the theorem.
\end{proof}

\section{Fillings with nearly equal volumes}\label{thin}

Theorem~\ref{exact} gives a uniform bound on the number of coefficient vectors at a single generalized volume in a band. When the filling coefficients lie at widely different scales, however, we cannot apply this theorem directly. Our strategy is to undo the longest fillings so that the remaining coefficients lie in a single band. Since this operation may change initially equal volumes by different amounts, we need two further estimates: a uniform count in a short volume interval and an estimate for the change of volume when some fillings are undone.

\subsection{Counting in short volume intervals}

We rescale the integral coefficient vectors into a bounded region and express the determinant gap by polynomial inequalities. This gives a compact configuration space from which, at positive scale, we recover real coefficient vectors satisfying the determinant gap. Theorem~\ref{exact} bounds the number of such vectors at a single volume. To obtain a quantitative lower bound on their volume spread, we use the {\L}ojasiewicz inequality.

A subset of a real analytic manifold $M$ is called \emph{semianalytic} if it is locally defined by finite Boolean combinations of real analytic equalities and inequalities. A subset $X\subset M$ is called \emph{subanalytic} if every point of $M$ has a neighborhood $U$ such that $X\cap U$ is the image of a relatively compact semianalytic subset of $M\times N$ under the projection onto $M$, for some real analytic manifold $N$. A function is called \emph{subanalytic} if its graph is subanalytic. We use the following form of the {\L}ojasiewicz inequality due to Bierstone and Milman.

\begin{theorem}[Bierstone--Milman {\cite[Theorem~6.4, p.~34]{BM}}]\label{lojacompact}
Let $K$ be a subset of a real analytic manifold and let $f,g:K\to\mathbb{R}$ be subanalytic functions with compact graphs. If $f^{-1}(0)\subseteq g^{-1}(0)$, then there exist constants $c,q>0$ such that
\[
|f(x)|\ge c|g(x)|^q
\qquad\text{for all }x\in K.
\]
\end{theorem}

\begin{prop}\label{thinprop}
Fix an integer $A\ge2$. There exist integers $B,K\ge1$ and $t_A>0$ such that, for every nonempty set $S$ of varying cusps, $\alpha\in K_S$, $0<t<t_A$ and $v\in\mathbb{R}$, there are at most $B$ integral coefficient vectors $x\in\Omega_S(R_M)$ satisfying
\[
t^{-1}\le\|x_j\|_2\le t^{-A}
\qquad\text{for all }j\in S,
\]
and
\[
v\le V_\alpha(x)\le v+t^K.
\]
\end{prop}

\begin{proof}
Fix $S$ and choose $B,e,t_*$ from Theorem~\ref{exact}, increasing $B$ if necessary so that $B\ge1$. Choose $0<\eta<\min\{1,t_*,\delta\}$, where $\delta$ is the constant in Lemma~\ref{mixed}. To apply Theorem~\ref{lojacompact}, we construct a compact configuration space $\mathcal C$ containing all configurations of $B+1$ distinct integral coefficient vectors in the band with common complementary data and $0<t\le\eta$, together with configurations at $t=0$.

Consider $B+1$ coefficient vectors $x_i=(x_{ij})_{j\in S}$ in the band, indexed by $1\le i\le B+1$. Write $a=t^A$ and set $y_i=ax_i=(y_{ij})_{j\in S}$. Since $\|x_{ij}\|_2\le t^{-A}$, we have $\|y_{ij}\|_2\le1$. If $x_{ij}$ has unit direction $(P_{ij},Q_{ij})$ and reciprocal norm $r_{ij}$, then
\[
r_{ij}y_{ij}=a(P_{ij},Q_{ij}).
\]

The ambient space of $\mathcal C$ is the product
\[
[0,\eta]\times K_S\times
\left((S^1\times[0,\eta])^S\times[-1,1]^N\right)^{B+1},
\]
with coordinates
\[
t,\quad \alpha,\quad
((P_{ij},Q_{ij}),r_{ij})_{j\in S},\quad y_i
\qquad (1\le i\le B+1).
\]
Impose the relations
\[
a\le r_{ij}\le t,\qquad
r_{ij}y_{ij}=a(P_{ij},Q_{ij}),\qquad
\|y_{ij}\|_2^2\le1
\]
for all $1\le i\le B+1$ and $j\in S$. For $t>0$, these relations recover the original coefficient vectors
\[
x_i=\frac{y_i}{a},\qquad
x_{ij}=\frac{(P_{ij},Q_{ij})}{r_{ij}},
\]
whose reciprocal norms satisfy $t^A\le r_{ij}\le t$. To ensure that these vectors are distinct, we also impose
\[
\|y_i-y_k\|_2^2\ge a^2
\qquad\text{for all }1\le i<k\le B+1.
\]
For $t>0$, this is equivalent to $\|x_i-x_k\|_2\ge1$, as holds for distinct integral vectors. 

We next express the determinant gap through degree $e$ in the rescaled coordinates. For every coordinate projection $\operatorname{pr}:\mathbb{R}^N\to\mathbb{R}^k$, with $1\le k\le N$, and every integer $0\le d\le e$, put $m=m_{k,d}$. For each list $i_1,\ldots,i_m$ of distinct indices in $\{1,\ldots,B+1\}$, form the determinant
\[
\Delta_a=
\det\left(a^{d-|\nu|}
\operatorname{pr}(y_{i_l})^\nu\right)_
{1\le l\le m,\ \nu\in J_{k,d}}
\]
and impose the inequality
\[
\Delta_a^2(\Delta_a^2-a^{2dm})\ge0.
\]
All these conditions are polynomial, since $|\nu|\le d$ and $a=t^A$. At positive scale, we have
\[
a^{d-|\nu|}\operatorname{pr}(y_{i_l})^\nu
=a^d\operatorname{pr}(x_{i_l})^\nu,
\]
and hence
\[
\Delta_a=a^{dm}
\Delta_{\operatorname{pr},d}(x_{i_1},\ldots,x_{i_m}).
\]
The imposed inequality is therefore equivalent to the corresponding determinant gap condition on the original coefficient vectors.

Let $\mathcal C$ be the subset of the above product space defined by all these relations and inequalities. It is a closed subset of a compact space and hence compact. Every choice of $B+1$ distinct integral coefficient vectors in the band with common complementary data $\alpha\in K_S$ and scale $0<t\le\eta$ determines a point of $\mathcal C$.

Write $t:\mathcal C\to[0,\eta]$ for the projection to the scale coordinate. For each configuration $c\in\mathcal C$, assemble the full tuple $\beta_i$ of normalized filling parameters by
\[
(\beta_i)_j=
\begin{cases}
((P_{ij},Q_{ij}),r_{ij}) & j\in S,\\
\alpha_j & j\notin S.
\end{cases}
\]
Define the corresponding volume functions by
\[
V_i(c)=W(\mathcal L_\varnothing((),\beta_i))
\qquad (1\le i\le B+1).
\]
Here $()$ denotes the empty tuple of prescribed meridians, so that $\mathcal L_\varnothing$ solves the normalized filling equations at all cusps. By our choice of $\eta<\delta$, Lemma~\ref{mixed} ensures that each $V_i$ extends real analytically to a neighborhood of $\mathcal C$. In particular, these volume functions are defined also at scale zero, without division by $a$.

For $t(c)>0$, we have $V_i(c)=V_\alpha(x_i)$. At $t(c)=0$, all radii on $S$ vanish, and the corresponding cusps are complete independently of their directions. Thus all $V_i(c)$ equal the volume determined by the common complementary data with the cusps on $S$ left complete.

Define the volume spread by
\[
D(c)=\max_{1\le i\le B+1}V_i(c)
-\min_{1\le i\le B+1}V_i(c).
\]
We claim that
\[
D^{-1}(0)\subseteq t^{-1}(0).
\]
Indeed, a configuration $c$ with $t(c)>0$ and $D(c)=0$ would give $B+1$ distinct real coefficient vectors with the same volume $V_1(c)$ in $\mathcal F_{\alpha,V_1(c)}(t(c))$, satisfying the determinant gap through degree $e$, contrary to Theorem~\ref{exact}.

The set $\mathcal C$ is semianalytic, since it is defined by finitely many polynomial equalities and inequalities. The functions $t$ and $D$ are continuous and have compact subanalytic graphs. For $D$, this follows by expressing its graph as the finite union of the graphs of $V_i-V_k$ restricted by the analytic inequalities specifying a maximum and a minimum. Applying Theorem~\ref{lojacompact} with $f=D$ and $g=t$, we obtain constants $c_0,q>0$ such that
\[
D(c)\ge c_0t(c)^q
\qquad\text{for all }c\in\mathcal C.
\]
Choose an integer $K>q$ and then $0<t_A\le\eta$ sufficiently small that $t_A^{K-q}<c_0$. For $0<t<t_A$, the volume spread of any $B+1$ distinct integral coefficient vectors in the band with common complementary data is therefore greater than $t^K$. Hence at most $B$ such vectors can have volumes in an interval of length $t^K$.

Finally, take the largest values of $B$ and $K$ and the smallest cutoff $t_A$ over the finitely many nonempty subsets $S$. Since $t<1$, increasing $K$ only shortens the interval. These choices prove the proposition.
\end{proof}

\subsection{Volume change on undoing fillings}

For a full tuple of normalized filling parameters
\[
x=((P_j,Q_j),r_j)_{j=1}^n
\in(S^1\times[0,\delta])^n,
\]
define
\[
V(x)=W(\mathcal L_\varnothing((),x)).
\]
For a subset $J\subseteq\{1,\ldots,n\}$, let $x^{\setminus J}$ be the tuple obtained by replacing $r_j$ by zero for $j\in J$ and leaving all other parameters unchanged. We refer to this operation as \emph{undoing the fillings on $J$}. For primitive integral filling coefficients, this amounts to drilling out the core geodesics of the filled cusps in $J$. By uniqueness in Lemma~\ref{mixed}, the directions at cusps with zero radius do not affect the meridian vector or the volume, so there is no need to replace them by $(1,0)$.

\begin{prop}\label{regain}
There exist constants $c_0,C_0>0$ such that, for every $x\in(S^1\times[0,\delta])^n$ and every subset $J\subseteq\{1,\ldots,n\}$,
\[
c_0\sum_{j\in J}r_j^2
\le V(x^{\setminus J})-V(x)
\le C_0\sum_{j\in J}r_j^2.
\]
\end{prop}

\begin{proof}
Define a path $x(\cdot):[0,1]\to(S^1\times[0,\delta])^n$ by
\[
x_j(s)=
\begin{cases}
((P_j,Q_j),sr_j) & j\in J,\\
((P_j,Q_j),r_j) & j\notin J.
\end{cases}
\]
Then $x(0)=x^{\setminus J}$ and $x(1)=x$. Put
\[
u(s)=\mathcal L_\varnothing((),x(s)),\quad
W_s=W(u(s))=V(x(s)),\quad
J_j(s)=\operatorname{Im}(\overline{u_j(s)}v_j(u(s))).
\]
We first establish the identity
\[
-2sW_s'=\sum_{j\in J}J_j(s)
\qquad (0<s\le1).
\]

Recall the product-rule identity on the finite cusps from Lemma~\ref{formlemma},
\[
2\pi\theta=\sum_{\text{finite }j}J_j
(\operatorname{Im}u_j\,\mathrm dp_j+
\operatorname{Im}v_j\,\mathrm dq_j).
\]
The same calculation for ordinary differentials along the present real path, together with \eqref{voldiff}, gives
\[
4\pi W_s'=\sum_{\text{finite }j}J_j(s)
\bigl(\operatorname{Im}u_j(s)\,p_j'(s)
+\operatorname{Im}v_j(u(s))\,q_j'(s)\bigr).
\]
For $j\in J$ with $r_j>0$, write $(p_j,q_j)=(P_j,Q_j)/r_j$. For $s>0$, the corresponding coefficient pair is
\[
(p_j(s),q_j(s))=(p_j/s,q_j/s).
\]
Hence the expression in parentheses is
\[
-\frac{p_j(s)\operatorname{Im}u_j(s)
+q_j(s)\operatorname{Im}v_j(u(s))}{s}
=-\frac{2\pi}{s},
\]
where the last equality follows from the imaginary part of the filling equation. Off $J$, the finite coefficient pairs are constant, so their derivatives vanish even though their peripheral logarithms may vary. Cusps that remain complete along the path have zero peripheral logarithms and contribute nothing. This proves the asserted identity.

By \eqref{area}, there are uniform constants $c,C>0$ such that
\[
cs^2r_j^2\le J_j(s)\le Cs^2r_j^2
\qquad\text{for all }j\in J,\quad 0\le s\le1.
\]
Integrating the identity gives
\[
V(x^{\setminus J})-V(x)
=\int_0^1\frac{\sum_{j\in J}J_j(s)}{2s}\,\mathrm ds.
\]
The integral converges at zero by the quadratic bound above. We obtain
\[
\frac{c}{4}\sum_{j\in J}r_j^2
\le V(x^{\setminus J})-V(x)
\le\frac{C}{4}\sum_{j\in J}r_j^2.
\]
Thus $c_0=c/4$ and $C_0=C/4$ suffice.
\end{proof}

\section{Fillings at different scales}\label{scales}

The filling coefficients at different cusps need not have comparable norms. We first count the fillings on a subset of cusps whose coefficients lie in a single band and then count the ways of filling the remaining cusps. The band must be chosen so that the volume change caused by undoing the longer fillings is small enough to apply Proposition~\ref{thinprop}.

From now on, we work with tuples of slopes, using the cuspwise representatives fixed in Section~\ref{NZthy}. Undoing fillings preserves the representatives at all retained cusps. Thus distinct extensions of a fixed partial filling give distinct integral coefficient vectors on the varying cusps.

For a slope tuple $\sigma$, define the reciprocal norms by
\[
r_i(\sigma)=
\begin{cases}
(p_i^2+q_i^2)^{-1/2} & \sigma_i\ne\infty,\\
0 & \sigma_i=\infty.
\end{cases}
\]
Fix a product neighborhood $\mathcal U_0$ of $(\infty,\ldots,\infty)$ in which all reciprocal norms are at most $\delta$, where $\delta$ is the constant in Lemma~\ref{mixed}. By Lemma~\ref{fillingvolume}, every $\sigma\in\mathcal U_0$ gives a hyperbolic filling, and its generalized filling volume equals $V(\sigma)=\operatorname{Vol}M(\sigma)$. For a subset $J\subseteq\{1,\ldots,n\}$, write $\sigma^{\setminus J}$ for the tuple obtained by leaving every cusp in $J$ complete and retaining the slopes outside $J$. By Proposition~\ref{regain}, choosing $H\ge\max\{1,c_0^{-1},nC_0\}$ gives
\begin{equation}\label{lowererase}
r_i(\sigma)^2\le H(V(\sigma^{\setminus J})-V(\sigma))
\qquad\text{for all }i\in J,
\end{equation}
and
\begin{equation}\label{uppererase}
0\le V(\sigma^{\setminus J})-V(\sigma)\le HR^2
\qquad\text{if }r_i(\sigma)\le R\text{ for all }i\in J.
\end{equation}

\begin{lemma}\label{indscale}
For each integer $0\le h\le n$, there exist integers $N_h,k_h\ge1$ and $\epsilon_h>0$ with the following property. Let $S\subseteq\{1,\ldots,n\}$ satisfy $|S|\le h$, and let $b\in\mathcal U_0$ be a fixed partial filling leaving the cusps in $S$ complete. For every $0<s\le1$ and $v\in\mathbb{R}$, there are at most $N_h$ tuples $\sigma\in\mathcal U_0$ satisfying
\[
\sigma^{\setminus S}=b,\qquad
s\le r_i(\sigma)\le\epsilon_h
\quad\text{for all }i\in S,
\]
and
\[
v\le V(\sigma)\le v+s^{k_h}.
\]
\end{lemma}

\begin{proof}
We proceed by induction on $h$. For $h=0$, the condition $\sigma^{\setminus S}=b$ forces $\sigma=b$, so we may take $N_0=k_0=1$ and $\epsilon_0=1$.

Suppose that $h\ge1$ and the assertion holds for $h-1$. Write $B(A),K(A),t_A$ for the constants of Proposition~\ref{thinprop}. To separate fillings at different scales, we choose a sequence of increasing band exponents $A_0,\ldots,A_h$.

Set
\[
\begin{aligned}
A_0&=2,\qquad A_{j+1}=A_j+K(A_j)+1
\quad(0\le j<h),\\
k_h&=\max\left\{k_{h-1},4,1+\max_{0\le j<h}K(A_j)\right\},\\
N_h&=h2^hN_{h-1}\max_{0\le j<h}B(A_j).
\end{aligned}
\]
Choose $\epsilon_h>0$ such that
\[
\epsilon_h<\min\left\{
\epsilon_{h-1},1,\frac{1}{2(H+1)},
\min_{0\le j<h}t_{A_j}
\right\}.
\]

Now fix $S,b,s,v$ as in the statement. If $|S|\le h-1$, the assertion follows directly from the induction hypothesis, since $\epsilon_h\le\epsilon_{h-1}$, $s^{k_h}\le s^{k_{h-1}}$ and $N_h\ge N_{h-1}$. We may therefore assume $|S|=h$. Let $\mathcal F$ be the set of all tuples satisfying the conditions of the lemma. Since $r_i(\sigma)\ge s>0$ for every $i\in S$, the coefficient norms at these cusps are bounded above by $s^{-1}$. Thus $\mathcal F$ is finite. If $\mathcal F$ is empty, there is nothing to prove. Otherwise, put
\[
t=\max_{\sigma\in\mathcal F,\ i\in S}r_i(\sigma).
\]
Then $s\le t\le\epsilon_h<1$. Choose $\sigma_*\in\mathcal F$ and $i_0\in S$ such that $r_{i_0}(\sigma_*)=t$. Since $\sigma_*^{\setminus S}=b$, inequality \eqref{lowererase} gives
\[
V(b)-V(\sigma_*)\ge\frac{t^2}{H}.
\]

We claim that every $\sigma\in\mathcal F$ has at least one radius $r_i(\sigma)$ in the band $[t^2,t]$, with $i\in S$. Otherwise, $r_i(\sigma)<t^2$ for every $i\in S$. Since the volumes of any two tuples in $\mathcal F$ differ by at most $s^{k_h}$, inequality \eqref{uppererase} gives
\[
\frac{t^2}{H}\le V(b)-V(\sigma_*)\le V(b)-V(\sigma)+s^{k_h}\le Ht^4+s^{k_h}\le(H+1)t^4,
\]
where the last inequality uses $s\le t<1$ and $k_h\ge4$. This contradicts $t\le\epsilon_h<1/(2(H+1))$.

For each $\sigma\in\mathcal F$, define
\[
S_j(\sigma)=\{i\in S:r_i(\sigma)\ge t^{A_j}\}
\qquad(0\le j\le h).
\]
Since $A_0=2$, the preceding claim and the strict increase of the exponents give
\[
\varnothing\ne S_0(\sigma)\subseteq S_1(\sigma)
\subseteq\cdots\subseteq S_h(\sigma)\subseteq S.
\]
As $|S|=h$, not all $h$ inclusions between successive sets can be strict. Let $j<h$ be the first index for which $S_j(\sigma)=S_{j+1}(\sigma)$, and denote this common nonempty set by $J$. We partition $\mathcal F$ according to the resulting pairs $(j,J)$.

The equality $S_j(\sigma)=S_{j+1}(\sigma)$ means that no radius at a cusp in $S$ lies in the interval $[t^{A_{j+1}},t^{A_j})$. Thus, in a fixed group, we retain the fillings on $J$ and undo those on $S\setminus J$. The resulting tuple $\sigma'=\sigma^{\setminus(S\setminus J)}$ satisfies
\[
(\sigma')^{\setminus J}=b,\qquad
t^{A_j}\le r_i(\sigma')\le t
\quad\text{for all }i\in J,
\]
and
\[
r_i(\sigma)<t^{A_{j+1}}
\qquad\text{for all }i\in S\setminus J.
\]
By \eqref{uppererase}, we have
\[
\begin{aligned}
0\le V(\sigma')-v
&=V(\sigma')-V(\sigma)+V(\sigma)-v\\
&\le Ht^{2A_{j+1}}+s^{k_h}\le(H+1)t^{K(A_j)+1}
\le t^{K(A_j)}.
\end{aligned}
\]
Here we used $s\le t<1$, $2A_{j+1},k_h\ge K(A_j)+1$ and $(H+1)t<1$.

All such tuples $\sigma'$ in the group have the same complementary data outside $J$. Since $t<t_{A_j}$, Proposition~\ref{thinprop} bounds the number of distinct $\sigma'$ by $B(A_j)$.

For each such $\sigma'$, the original tuples $\sigma$ giving rise to it satisfy
\[
\sigma^{\setminus(S\setminus J)}=\sigma',\qquad
s\le r_i(\sigma)\le\epsilon_{h-1}
\quad\text{for all }i\in S\setminus J,
\]
and
\[
v\le V(\sigma)\le v+s^{k_{h-1}}.
\]
Since $J\ne\varnothing$, there are at most $h-1$ cusps in $S\setminus J$. Applying the induction hypothesis with varying cusp set $S\setminus J$, partial filling $\sigma'$ and the same $s,v$, we obtain at most $N_{h-1}$ extensions of each $\sigma'$. Hence the number of original tuples in the group is at most $B(A_j)N_{h-1}$.

There are at most $h2^h$ possible pairs $(j,J)$. Summing over the groups gives
\[
\#\mathcal F\le h2^hN_{h-1}
\max_{0\le j<h}B(A_j)=N_h.
\]
This proves the induction step.
\end{proof}

For a slope $\sigma_i$ on a Euclidean cusp torus $T_i$, define its \emph{normalized length} by
\[
L_i(\sigma_i)=\frac{\ell_{T_i}(\sigma_i)}{\sqrt{\operatorname{Area}(T_i)}},
\]
where $\ell_{T_i}(\sigma_i)$ is the Euclidean length of the slope on $T_i$. This is independent of the choice of cusp torus. If $\sigma_i$ is represented by $p_i\mu_i+q_i\lambda_i$ in the fixed basis $(\mu_i,\lambda_i)$ of $H_1(T_i;\mathbb{Z})$, then
\[
L_i(\sigma_i)^2
=\frac{|p_i+q_i\tau_i|^2}{\operatorname{Im}\tau_i}.
\]
This is the quadratic form $Q_i(p_i,q_i)$ appearing in the Neumann--Zagier volume asymptotics \cite[Theorem~1A]{NZ}.

\begin{theorem}\label{lengthcount}
There exist a neighborhood $\mathcal U$ of $(\infty,\ldots,\infty)$ and integers $B,k\ge1$ such that, for every sufficiently large $T$ and every $v\in\mathbb{R}$, there are at most $B$ tuples $\sigma\in\mathcal U$ satisfying
\[
v\le\operatorname{Vol}M(\sigma)\le v+T^{-k}
\]
for which every filling slope has normalized length at most $T$.
\end{theorem}

\begin{proof}
Let $N_n,k_n,\epsilon_n$ be the constants in Lemma~\ref{indscale}. Choose a product neighborhood $\mathcal U\subseteq\mathcal U_0$ in which all reciprocal norms are at most $\epsilon_n$. Since the cusp shapes have positive imaginary parts, there is a constant $0<c\le1$ such that
\[
L_i(\sigma_i)\ge c\sqrt{p_i^2+q_i^2}
\]
for every cusp $i$ and every slope $\sigma_i$ on that cusp. Thus the normalized length bound implies
\[
r_i(\sigma)\ge\frac{c}{T}
\qquad\text{for all }i\text{ with }\sigma_i\ne\infty.
\]
Put $k=k_n+1$ and take $T$ sufficiently large that $T^{-k}\le(c/T)^{k_n}$. For each $I\subseteq\{1,\ldots,n\}$, consider the tuples $\sigma$ with support $I=\{i:\sigma_i\ne\infty\}$. Applying Lemma~\ref{indscale} with $h=n$, $S=I$, $b=(\infty,\ldots,\infty)$ and $s=c/T$, we obtain at most $N_n$ tuples on each support satisfying the conditions of the theorem. Since there are $2^n$ possible supports, the bound $B=2^nN_n$ suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $\mathcal U$ and $B$ from Theorem~\ref{lengthcount}. For any finite subset of a volume level in $\mathcal U$, choose $T$ sufficiently large that every filling slope occurring in the subset has normalized length at most $T$. Theorem~\ref{lengthcount} bounds its cardinality by $B$. Thus every volume level in $\mathcal U$ contains at most $B$ slope tuples.
\end{proof}

\section{From fillings to isometry classes}\label{isometry}

We now deduce Theorem~\ref{global} from Theorem~\ref{main}.

\begin{proof}[Proof of Theorem~\ref{global}]
Let $N_{\rm or}(v)$ denote the number of isometry classes of orientable complete hyperbolic three-manifolds of volume $v$. By Jørgensen--Thurston theory \cite[\S\S5.8, 5.10--5.12]{Thurston}, the space of orientable complete hyperbolic three-manifolds of volume at most $C$ is compact in the geometric topology. Closed manifolds are isolated, and a sequence converging geometrically to a cusped manifold is eventually obtained from it by partial Dehn fillings whose slope tuples tend to the complete tuple.

For each cusped manifold, we may therefore take a geometric neighborhood sufficiently small that every manifold in it admits a filling presentation in the slope neighborhood given by Theorem~\ref{main}. This gives a uniform bound on the volume multiplicities in each such neighborhood. For a closed manifold, the bound is one. Taking a finite subcover and summing the corresponding bounds gives a uniform bound on $N_{\rm or}(v)$ for $0<v\le C$.

For the nonorientable case, every nonorientable hyperbolic three-manifold of volume $v$ has an orientable double cover $X$ of volume $2v$ and arises as the quotient of $X$ by a fixed-point-free orientation-reversing isometric involution. There is a universal constant $c>0$ such that $|\operatorname{Isom}(X)|\le c\operatorname{Vol}(X)$ \cite[\S11, p.~345]{Lackenby}. Thus each such $X$ gives rise to at most $2cv$ nonorientable isometry classes, and hence
\[
N(v)\le N_{\rm or}(v)+2cvN_{\rm or}(2v).
\]
Applying the orientable bound on $(0,2C]$ proves the theorem.
\end{proof}

While Theorem~\ref{global} bounds the number of isometry classes, the restriction to sufficiently long fillings in Theorem~\ref{main} cannot in general be removed when there are at least two cusps. Rieck and Yamashita describe a simple knot exterior in $Y\mathbin{\#}(T^2\times[0,1])$ admitting infinitely many multislopes yielding the same hyperbolic manifold $Y$ \cite[\S9, p.~3491, before Theorem~9.1]{RY}. The following construction works for any specified number of cusps at least two.

\begin{prop}\label{cosmetic}
For any closed orientable hyperbolic three-manifold $Y$ and any integer $n\ge2$, there exists an $n$-cusped hyperbolic three-manifold with infinitely many distinct tuples of slopes whose fillings are homeomorphic to $Y$.
\end{prop}

\begin{proof}
Remove tubular neighborhoods of $n-1$ unknots lying in disjoint balls in $Y$, and denote the resulting manifold by $X$. By Myers' theorem, there is a knot in the interior of $X$ whose exterior has complete finite-volume hyperbolic interior \cite[Corollary~6.3]{Myers}. Denote this $n$-cusped hyperbolic manifold by $M$. Filling the new cusp along its meridian $\mu_0$ recovers $X$.

On each of the original boundary tori, indexed by $1\le j\le n-1$, let $\mu_j$ be the meridian and $\lambda_j$ the longitude bounding the truncated spanning disk of the corresponding unknot. Then
\[
M(\mu_0,\mu_1+k_1\lambda_1,\ldots,
\mu_{n-1}+k_{n-1}\lambda_{n-1})\cong Y
\]
for all $k_1,\ldots,k_{n-1}\in\mathbb Z$.
\end{proof}

\begin{example}
Consider the three-component link $L=\textnormal{L12n1604}$ with components $(U,J,K)$ in \texttt{SnapPy} cusp order $(0,1,2)$, as shown in Figure~\ref{L12n1604}. The two-cusped manifold $M=L(\infty,\infty,(5,1))$ and the closed manifold $Y=\textnormal{m004}(5,1)$ are hyperbolic, where \textnormal{m004} is the figure-eight knot complement. The hyperbolicity of both manifolds was verified using interval arithmetic in \texttt{SnapPy} \cite{SnapPy}.

\begin{figure}[htb]
\definecolor{linkcolor0}{RGB}{183, 154, 212}
\definecolor{linkcolor1}{RGB}{228, 179, 213}
\definecolor{linkcolor2}{RGB}{108, 204, 80}
\begin{tikzpicture}[line width=1.8, line cap=round, line join=round, scale=.9]
  \begin{scope}[color=linkcolor0]
    \draw (0.94, 3.67) .. controls (0.35, 3.59) and (0.14, 2.92) .. 
          (0.13, 2.27) .. controls (0.13, 1.57) and (0.67, 0.98) .. 
          (1.36, 0.98) .. controls (1.99, 0.99) and (2.64, 1.25) .. (2.74, 1.84);
    \draw (2.74, 1.84) .. controls (2.79, 2.08) and (2.84, 2.35) .. (2.80, 2.57);
    \draw (2.75, 2.93) .. controls (2.70, 3.27) and (2.41, 3.50) .. (2.08, 3.63);
    \draw (2.08, 3.63) .. controls (1.83, 3.72) and (1.56, 3.75) .. (1.30, 3.72);
  \end{scope}
  \begin{scope}[color=linkcolor1]
    \draw (5.60, 4.09) .. controls (5.72, 3.45) and (6.20, 2.97) .. (6.76, 2.63);
    \draw (6.76, 2.63) .. controls (7.47, 2.19) and (7.55, 1.19) .. (6.89, 0.77);
    \draw (6.59, 0.57) .. controls (6.02, 0.21) and (5.30, 0.13) .. 
          (4.69, 0.44) .. controls (4.19, 0.69) and (3.73, 1.07) .. (3.68, 1.62);
    \draw (3.64, 1.99) .. controls (3.62, 2.25) and (3.62, 2.51) .. (3.65, 2.77);
    \draw (3.65, 2.77) .. controls (3.76, 3.65) and (4.65, 4.14) .. (5.57, 4.27);
    \draw (5.57, 4.27) .. controls (6.23, 4.36) and (6.90, 4.39) .. (7.56, 4.31);
    \draw (7.92, 4.26) .. controls (8.92, 4.14) and (9.79, 3.45) .. 
          (9.81, 2.49) .. controls (9.82, 1.70) and (9.65, 0.87) .. 
          (8.97, 0.53) .. controls (8.27, 0.18) and (7.46, 0.37) .. (6.74, 0.67);
    \draw (6.74, 0.67) .. controls (6.01, 0.98) and (5.93, 2.00) .. (6.61, 2.52);
    \draw (6.90, 2.74) .. controls (7.39, 3.12) and (7.70, 3.67) .. (7.74, 4.29);
    \draw (7.74, 4.29) .. controls (7.77, 4.74) and (7.77, 5.23) .. 
          (7.43, 5.51) .. controls (7.21, 5.69) and (6.95, 5.82) .. 
          (6.67, 5.83) .. controls (6.49, 5.83) and (6.28, 5.84) .. (6.15, 5.73);
    \draw (5.87, 5.51) .. controls (5.69, 5.37) and (5.63, 5.14) .. (5.58, 4.92);
    \draw (5.58, 4.92) .. controls (5.55, 4.76) and (5.51, 4.58) .. (5.54, 4.45);
  \end{scope}
  \begin{scope}[color=linkcolor2]
    \draw (3.66, 1.81) .. controls (3.98, 1.79) and (4.29, 1.99) .. 
          (4.28, 2.28) .. controls (4.26, 2.54) and (4.09, 2.77) .. (3.84, 2.77);
    \draw (3.47, 2.76) .. controls (3.24, 2.76) and (3.01, 2.75) .. (2.78, 2.75);
    \draw (2.78, 2.75) .. controls (2.35, 2.74) and (1.98, 3.06) .. (2.05, 3.45);
    \draw (2.11, 3.81) .. controls (2.29, 4.84) and (4.00, 4.88) .. (5.40, 4.91);
    \draw (5.76, 4.92) .. controls (6.12, 4.93) and (6.28, 5.38) .. (6.01, 5.62);
    \draw (6.01, 5.62) .. controls (5.59, 6.00) and (4.37, 5.87) .. 
          (3.47, 5.77) .. controls (2.29, 5.65) and (1.27, 4.85) .. (1.12, 3.69);
    \draw (1.12, 3.69) .. controls (1.00, 2.75) and (1.64, 1.88) .. (2.56, 1.84);
    \draw (2.93, 1.83) .. controls (3.17, 1.82) and (3.42, 1.81) .. (3.66, 1.81);
  \end{scope}
  \node at (-.2,1.2) {$U$};
  \node at (1,5) {$J$};
  \node at (10.4,3) {$K$};
\end{tikzpicture}
\caption{The link $\textnormal{L12n1604.}$}\label{L12n1604}
\end{figure}

Meridional filling on the $J$-cusp of the exterior of $L$ leaves the unknot $U$ in a ball disjoint from the figure-eight knot $K$. Filling $K$ along $(5,1)$ therefore gives the exterior of an unknot in a ball in $Y$. Twisting along the truncated spanning disk of $U$ gives
\[
M((1,k),(1,0))\cong Y
\qquad\text{for all }k\in\mathbb Z.
\]
\end{example}

\appendix
\section{The Lean formalization}\label{app:lean}

The \href{\AppRepo/tree/\AppRevision}{\textcolor{blue}{\texttt{hyperbolic-dehn}}} library contains a Lean proof of Theorem~\ref{main}. The deduction of Theorem~\ref{global} using J{\o}rgensen--Thurston theory and orientable double covers is not formalized.

\smallskip
\noindent\textbf{The formal statement.} Write $M=\mathbb{H}^3/\Gamma$. In upper half-space $(z,t)$, $t>0$, the action is the usual one of $\mathrm{PSL}_2(\mathbb{C})$, and \AppDecl{Hyperbolic3/Volume}{460-L464}{hyperbolicVolume_eq_withDensity} gives the volume element $t^{-3}\,dx\,dy\,dt$, where $z=x+iy$. The following hypotheses say that $\Gamma<\mathrm{PSL}_2(\mathbb{C})$ is discrete and torsion-free, that $M$ has finite volume, and that it has at least one cusp.
\begin{leanblock}
variable (Γ : Subgroup (PSL(2, ℂ)))
    (hdisc : IsDiscrete (Γ : Set (PSL(2, ℂ))))
    (htf : ∀ γ : Γ, IsOfFinOrder γ → γ = 1)
    (hvol : covolume Γ Hyperbolic3 Hyperbolic3.hyperbolicVolume < ⊤)
variable [Nonempty (Cusp Γ)]
local notation "Vol" => fillingVolume Γ hdisc htf hvol
\end{leanblock}

In the namespace \lstinline|HyperbolicDehn.VolumeMultiplicity| the theorem reads as follows.
\begin{leanblock}[alsoletter={_},emph={sufficiently_long_simultaneous_volume_fiber_bound},emphstyle={\href{\AppSource{VolumeMultiplicity/Theorem}{119-L122}}}]
theorem sufficiently_long_simultaneous_volume_fiber_bound :
    ∃ U ∈ fillingFilter,
      ∃ B : ℕ, ∀ v : ℝ,
        {σ ∈ U | Vol σ = v}.Finite ∧ {σ ∈ U | Vol σ = v}.ncard ≤ B
\end{leanblock}
\noindent The explicit \lstinline|Finite| conjunct matters because Lean assigns \lstinline|Set.ncard| the value zero on an infinite set.

\smallskip
\noindent\textbf{Cusps and the filling filter.} The type \AppDecl{Kleinian/Cusp/Basic}{90-L91}{Cusp} $\Gamma$ is the set of $\Gamma$-orbits of fixed points of parabolic elements of $\Gamma$ on the ideal boundary.
\begin{leanblock}
abbrev Cusp (Γ : Subgroup (PSL(2, ℂ))) :=
  MulAction.orbitRel.Quotient Γ (ParabolicFixedPoint Γ)
\end{leanblock}

For a cusp $c$, let $g_c\in\mathrm{PSL}_2(\mathbb{C})$ send a representative to $\infty$. In these coordinates its stabilizer consists of translations with periods in the lattice \AppDecl{Kleinian/Cusp/Basic}{125-L129}{Cusp.lattice},
\[
\Lambda_c=\{m\in\mathbb C : (z\mapsto z+m)\in g_c\Gamma g_c^{-1}\}.
\]
This is a full lattice by \AppDecl{Kleinian/Cusp/Lattice}{420-L428}{Cusp.isZLattice_toIntSubmodule}. On the cusp torus $\mathbb{C}/\Lambda_c$, the isomorphism \AppDecl{Kleinian/Cusp/Torus}{345-L353}{fundamentalGroupEquivLattice} identifies the class of a loop lifting from $z$ to $z+m$ with its period $m$.

The predicate \AppDecl{Kleinian/Cusp/Slope}{31-L34}{IsPrimitive} singles out the periods
\[
\Lambda_c^{\mathrm{prim}}
  =\{m\in\Lambda_c : \forall n\in\mathbb Z,\ \forall w\in\Lambda_c,\ m=nw\implies n=\pm1\}.
\]
The slope space and its one-point compactification are
\[
\Sigma_c=\Lambda_c^{\mathrm{prim}}/\{\pm1\},\qquad
\widehat{\Sigma}_c=\Sigma_c\cup\{\infty\}.
\]
In \AppDecl{Kleinian/Cusp/Slope}{112-L116}{Cusp.Slope}, the action of $\mathbb{Z}^\times$ identifies the two signs.
\begin{leanblock}
@[expose] def Cusp.Slope
    {Γ : Subgroup (PSL(2, ℂ))} (c : Cusp Γ) : Type _ :=
  MulAction.orbitRel.Quotient ℤˣ
    (primitiveElements c.lattice.toIntSubmodule)
\end{leanblock}

A slope tuple $\sigma\in\prod_c\widehat{\Sigma}_c$ has an entry of type \AppDecl{Kleinian/Cusp/Filling}{119-L122}{Cusp.ExtendedSlope} at each cusp, with $\sigma(c)=\infty$ meaning that the cusp remains complete. The neighborhoods of the all-complete tuple are given by \AppDecl{DehnFilling/Deformation/IntrinsicSlopes}{36-L39}{fillingFilter}.
\begin{leanblock}
@[expose] def fillingFilter {Γ : Subgroup (PSL(2, ℂ))} :
    Filter (∀ c : Cusp Γ, c.ExtendedSlope) :=
  Filter.pi fun c =>
    Filter.cofinite ⊔ pure (∞ : c.ExtendedSlope)
\end{leanblock}
\noindent Since there are finitely many cusps, $U$ belongs to this filter precisely when it contains a product $\prod_c(\widehat{\Sigma}_c\setminus E_c)$ with $E_c\subset\Sigma_c$ finite at every cusp. The term \lstinline|pure| $\infty$ ensures that each cuspwise neighborhood contains the complete entry, so that any subset of the cusps may remain complete.

\smallskip
\noindent\textbf{The volume of Dehn fillings.} For each slope tuple $\sigma$, \AppDecl{DehnFilling/FillingRepresentation}{141-L145}{fillingRepresentation} defines a representation $\rho_\sigma:\Gamma\to\mathrm{PSL}_2(\mathbb{C})$. The definition of \AppDecl{DehnFilling/Volume}{45-L47}{fillingVolume} takes the real value of the covolume of its image.
\begin{leanblock}
@[expose] def fillingVolume (σ : ∀ c : Cusp Γ, c.ExtendedSlope) : ℝ :=
  (covolume (fillingRepresentation Γ hdisc htf hvol σ).range
    Hyperbolic3 Hyperbolic3.hyperbolicVolume).toReal
\end{leanblock}
\noindent By \AppDecl{DehnFilling/Theorem}{55-L63}{hyperbolic_dehn_filling}, on a filling neighborhood the kernel of $\rho_\sigma$ is the normal closure of the prescribed slopes and its image $G_\sigma=\rho_\sigma(\Gamma)$ is discrete, torsion-free and of finite covolume. Thus $\mathbb{H}^3/G_\sigma$ is a complete hyperbolic manifold of finite volume. Mathlib defines the \href{https://github.com/leanprover-community/mathlib4/blob/fc4f59e577feb1a4956671bc04ac18aaaf8cd842/Mathlib/MeasureTheory/Group/FundamentalDomain.lean\#L674-L680}{\textcolor{blue}{covolume}} of an action as the ambient measure of a chosen fundamental domain, with value zero if none exists. Here a measurable fundamental domain exists, and \AppDecl{Kleinian/QuotientVolume}{294-L300}{quotientVolume_univ_eq_covolume} identifies its volume in $\mathbb{H}^3$ with the total hyperbolic volume of the quotient. Consequently,
\[
\mathrm{Vol}\,\sigma=\operatorname{Vol}(\mathbb H^3/G_\sigma).
\]

On a filling neighborhood, \AppDecl{DehnFilling/Theorem}{81-L113}{topological_dehn_filling} gives a homeomorphism between $\mathbb{H}^3/G_\sigma$ and the manifold obtained by gluing one open solid torus to $M$ at each filled cusp. The attaching map takes the disk meridian to the prescribed slope $\sigma(c)$. Thus
\[
M(\sigma)\cong\mathbb H^3/G_\sigma,
\]
and transporting the complete hyperbolic metric to $M(\sigma)$ gives
\[
\operatorname{Vol} M(\sigma)=\mathrm{Vol}\,\sigma.
\]

Intersect $U$ with the neighborhoods from the two filling theorems. This is still a neighborhood of the all-complete tuple, and every filling there is hyperbolic. For each $v$ the restricted fiber is a subset of the original finite fiber, so the same bound $B$ proves Theorem~\ref{main}.

\smallskip
\noindent\textbf{Other formalized results.}
The library's formalization of Thurston's hyperbolic Dehn filling theorem consists of the geometric and topological filling theorems above and the following two metric conclusions. For sufficiently long fillings, the inclusion of the deformed manifold extends to an isometry from its \AppResult{DehnFilling/Theorem}{128-L142}{metric completion} onto $\mathbb{H}^3/G_\sigma$. The completion adds one \AppResult{DehnFilling/Theorem}{157-L170}{embedded closed geodesic} at each filled cusp.

For each choice of positive cusp weights, radial projection of the facets of the decorated convex hull gives a locally finite tessellation of $\mathbb{H}^3$ by convex ideal polyhedra. Its quotient is a finite \AppResult{EpsteinPenner/Realization}{480-L490}{Epstein--Penner decomposition} of $M$. A \AppResult{GeometricTriangulation/EpsteinPenner}{140-L151}{tetrahedral refinement} compatible with the face pairings yields a \AppResult{GeometricTriangulation/Realization}{338-L347}{positive geometric ideal triangulation} of $M$, as in Ge's theorem used in Section~\ref{NZthy}.

Near the complete structure, the meridian logarithms $u_j$ give \AppResult{Deformation/PeripheralParameters}{70-L75}{local holomorphic coordinates} on the geometric deformation space. The longitude logarithms $v_j(u)$ are \AppResult{Deformation/PeripheralParameters}{166}{holomorphic} in these coordinates, and the shape volume $W$ satisfies the \AppResult{NeumannZagier/Volume}{214-L218}{Neumann--Zagier differential formula}~\eqref{voldiff}. For the fixed peripheral bases of Section~\ref{NZthy}, there is a constant $C>0$ such that for all sufficiently long fillings $\sigma$ the \AppResult{NeumannZagier/VolumeFormula}{504-L520}{filling volume} and \AppResult{NeumannZagier/CoreLength}{559-L574}{core lengths} $\ell_i$ satisfy
\[
\begin{aligned}
\left|\operatorname{Vol} M(\sigma)-\operatorname{Vol} M+\frac{\pi}{2}\sum_{i\in I}\ell_i\right|
  &\le C\sum_{j\in I}\frac{1}{p_j^4+q_j^4},\\
\left|\ell_i-\frac{2\pi\operatorname{Im}\tau_i}{|p_i+q_i\tau_i|^2}\right|
  &\le C\sum_{j\in I}\frac{1}{p_j^4+q_j^4}\qquad(i\in I).
\end{aligned}
\]
Here $I$ is the set of filled cusps and $(p_j,q_j)$ are the primitive coefficients at cusp $j\in I$, with sign chosen according to the filling equation~\eqref{fillingeq}.

\smallskip
\noindent\textbf{Differences in the formal proof.}
Lemma~\ref{fillingvolume} allows arbitrary signs in identifying generalized and hyperbolic filling volume. Lean fixes \AppResult{NeumannZagier/VolumeFormula}{149-L154}{one coherent choice of signed primitive representatives}. This supplies the identity for a representative of every sufficiently long slope tuple, which suffices for counting.

Proposition~\ref{interp} provides a common approximation space for all bounded holomorphic functions. In the determinant argument, however, only finitely many such functions are involved. Lean \AppResult{Analysis/ComplexGeometry/Interpolation/Fibers}{171-L183}{approximates their evaluation matrix} by one of bounded rank, with a radius chosen after the truncation order.

In the proof of Proposition~\ref{thinprop}, Lean uses the \AppResult{VolumeMultiplicity/Counting/ShortIntervals}{32-L34}{mean of squared volume differences} from the first tuple instead of the volume spread. For a configuration $c\in\mathcal C$ it is
\[
\frac{1}{B+1}\sum_{i=1}^{B+1}\bigl(V_i(c)-V_1(c)\bigr)^2.
\]
This mean vanishes exactly when the volumes agree and is at most $\delta^2$ when they lie in an interval of width $\delta$.

\smallskip
\noindent\textbf{Proof verification.}
The source links in this appendix refer to a fixed revision of the library. In a fresh checkout of this revision, follow the \href{\AppRepo/blob/\AppRevision/verification/README.md}{\textcolor{blue}{verification instructions}} to build all production modules with the pinned toolchain and strict settings. Then run \href{\AppRepo/blob/\AppRevision/verification/FinalCheck.lean}{\textcolor{blue}{\texttt{FinalCheck.lean}}} separately with the same configuration. The client checks the displayed theorem against an independently written expected proposition. It also verifies that the theorem depends on exactly three axioms: \lstinline|propext|, \lstinline|Classical.choice| and \lstinline|Quot.sound|.

\bibliographystyle{amsplain}
\bibliography{references}

@article{BN,
	author = {Binyamini, Gal and Novikov, Dmitry},
	doi = {10.1112/S0010437X17007333},
	journal = {Compos. Math.},
	number = {10},
	pages = {2171--2194},
	title = {The {Pila--Wilkie} theorem for subanalytic families: a complex analytic approach},
	volume = {153},
	year = {2017}}

@misc{Thurston,
	author = {Thurston, William P.},
	note = {Princeton University lecture notes, \href{https://library.slmath.org/books/gt3m/}{electronic edition 1.1 (2002)}},
	title = {The geometry and topology of three-manifolds},
	year = {1980}}

@article{Lackenby,
	author = {Lackenby, Marc},
	doi = {10.1007/s10711-021-00618-x},
	journal = {Geom. Dedicata},
	pages = {319--351},
	title = {Links with splitting number one},
	volume = {214},
	year = {2021}}

@misc{Stacks,
	author = {The {Stacks Project Authors}},
	howpublished = {\url{https://stacks.math.columbia.edu}},
	title = {Stacks Project},
	year = {2026}}

@article{Ax,
	author = {Ax, James},
	doi = {10.2307/1970774},
	journal = {Ann. of Math. (2)},
	pages = {252--268},
	title = {On {Schanuel}'s conjectures},
	volume = {93},
	year = {1971}}

@article{BP,
	author = {Bombieri, Enrico and Pila, Jonathan},
	doi = {10.1215/S0012-7094-89-05915-2},
	journal = {Duke Math. J.},
	pages = {337--357},
	title = {The number of integral points on arcs and ovals},
	volume = {59},
	year = {1989}}

@misc{Ge,
	archiveprefix = {arXiv},
	author = {Ge, Huabin},
	eprint = {2609.27635},
	note = {\href{https://arxiv.org/abs/2609.27635v1}{arXiv:2609.27635v1}},
	primaryclass = {math.GT},
	title = {Geometric ideal triangulations of hyperbolic 3-manifolds},
	year = {2026}}

@incollection{HM,
	address = {Providence, RI},
	author = {Hodgson, Craig D. and Masai, Hidetoshi},
	booktitle = {Geometry and topology down under},
	doi = {10.1090/conm/597/11767},
	pages = {295--320},
	publisher = {Amer. Math. Soc.},
	series = {Contemp. Math.},
	title = {On the number of hyperbolic 3-manifolds of a given volume},
	volume = {597},
	year = {2013}}

@article{Jeon,
	author = {Jeon, BoGwang},
	doi = {10.1090/tran/8371},
	journal = {Trans. Amer. Math. Soc.},
	pages = {3947--3969},
	title = {On the number of hyperbolic {Dehn} fillings of a given volume},
	volume = {374},
	year = {2021}}

@misc{JO,
	archiveprefix = {arXiv},
	author = {Jeon, BoGwang and Oh, Sunul},
	eprint = {2308.11574},
	note = {\href{https://arxiv.org/abs/2308.11574v2}{arXiv:2308.11574v2}},
	primaryclass = {math.GT},
	title = {Hyperbolic {Dehn} filling, volume, and transcendentality},
	year = {2025}}

@article{NZ,
	author = {Neumann, Walter D. and Zagier, Don},
	doi = {10.1016/0040-9383(85)90004-7},
	journal = {Topology},
	pages = {307--332},
	title = {Volumes of hyperbolic three-manifolds},
	volume = {24},
	year = {1985}}

@incollection{Gromov,
	author = {Gromov, Michael},
	booktitle = {S{\'e}minaire Bourbaki, 32e ann{\'e}e, 1979/80},
	note = {\href{https://www.numdam.org/item/SB_1979-1980__22__40_0/}{Expos{\'e} 546}},
	pages = {40--53},
	publisher = {Springer},
	series = {Lecture Notes in Math.},
	title = {Hyperbolic manifolds according to {Thurston} and {J{\o}rgensen}},
	volume = {842},
	year = {1981}}

@article{Myers,
	author = {Myers, Robert},
	doi = {10.1090/S0002-9947-1982-0664030-0},
	journal = {Trans. Amer. Math. Soc.},
	pages = {75--91},
	title = {Simple knots in compact, orientable 3-manifolds},
	volume = {273},
	year = {1982}}

@article{RY,
	author = {Rieck, Yo'av and Yamashita, Yasushi},
	doi = {10.2140/agt.2016.16.3445},
	journal = {Algebr. Geom. Topol.},
	pages = {3445--3521},
	title = {Cosmetic surgery and the link volume of hyperbolic 3-manifolds},
	volume = {16},
	year = {2016}}

@article{PW,
	author = {Pila, Jonathan and Wilkie, A. J.},
	doi = {10.1215/S0012-7094-06-13336-7},
	journal = {Duke Math. J.},
	number = {3},
	pages = {591--616},
	title = {The rational points of a definable set},
	volume = {133},
	year = {2006}}

@article{BM,
	author = {Bierstone, Edward and Milman, Pierre D.},
	doi = {10.1007/BF02699126},
	journal = {Inst. Hautes \'Etudes Sci. Publ. Math.},
	number = {67},
	pages = {5--42},
	title = {Semianalytic and subanalytic sets},
	year = {1988}}

@misc{SnapPy,
	author = {Culler, Marc and Dunfield, Nathan M. and Goerner, Matthias and Weeks, Jeffrey R.},
	howpublished = {Version 3.3.2, \url{https://snappy.computop.org/}},
	title = {{SnapPy}, a computer program for studying the geometry and topology of \(3\)-manifolds}}

@book{ADH,
	address = {Princeton, NJ},
	author = {Aschenbrenner, Matthias and van den Dries, Lou and van der Hoeven, Joris},
	publisher = {Princeton University Press},
	series = {Annals of Mathematics Studies},
	title = {Asymptotic differential algebra and model theory of transseries},
	volume = {195},
	year = {2017}}

\end{document}